\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[british]{babel}
\usepackage{tikz}
\usepackage{lmodern,microtype}
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx,enumitem,xcolor,fancyhdr}
\definecolor{ink}{HTML}{173957}
\definecolor{link}{HTML}{006660}
\definecolor{secondary}{HTML}{465E74}
\usepackage[unicode,colorlinks,linkcolor=link,urlcolor=link,citecolor=link,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,
  pdftitle={An elementary upper bound for equivalence of deterministic pushdown automata},
  pdfauthor={Petr Jančar, Tomáš Masopust and Petr Osička},
  pdfsubject={Formal languages and automata theory},
  pdfkeywords={deterministic pushdown automata, equivalence, elementary complexity}]{hyperref}
\setlist{leftmargin=1.65em,topsep=4pt,itemsep=3pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\eps}{\varepsilon}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathcal T}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\dd}{\partial}
\newcommand{\te}[1]{\textup{Theorem~\ref{#1}}}
\newcommand{\lema}[1]{\textup{Lemma~\ref{#1}}}
\newcommand{\sref}[1]{\textup{Section~\ref{#1}}}
\newcommand{\appref}[1]{\textup{Appendix~\ref{#1}}}
\newcommand{\shorthead}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\step}[1]{\xrightarrow{\ #1\ }}
\newcommand{\NT}{\mathcal N}
\newcommand{\DL}{D_{\rm loc}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\etime}[1]{\textup{#1-EXPTIME}}
\newcommand{\proofpart}[1]{\par\medskip\noindent\textit{#1}\quad\ignorespaces}
\title{\vspace*{-1.2em}\bfseries An elementary upper bound for equivalence\\
of deterministic pushdown automata}
\newcommand{\email}[1]{\href{mailto:#1}{\texttt{#1}}}
\author{Petr Jan\v{c}ar \qquad Tom\'a\v{s} Masopust \qquad Petr Osi\v{c}ka\\[4pt]
  \normalsize Department of Computer Science, Faculty of Science\\
  \normalsize Palack\'y University Olomouc, Czech Republic\\[2pt]
  \small \email{petr.jancar@upol.cz}\quad
  \email{tomas.masopust@upol.cz}\quad
  \email{petr.osicka@upol.cz}}
\date{\normalsize 1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We give a deterministic $5$-EXPTIME algorithm for deciding whether
two deterministic pushdown automata accept the same language,
allowing unrestricted silent moves. We reduce the problem to
equality of finite trace sets. Our search for a distinguishing word
uses one unbounded stack. It compares prefixes that leave one
machine in the same configuration. If these comparisons fail to
shorten a shortest distinction, we represent the differences at
that length by a graph with one level per original stack cell.
Widely separated arrival times at one level allow induction on
the number of states. Otherwise the transfers between successive
cuts at fixed input lengths have bounded rank. We show that a
nonzero product of these transfers violates a polynomial identity
inherited from the initial pair. The detection argument uses
Theorem~20 of a 2026 preprint by Balasubramanian and Majumdar
on noncommutative algebraic branching programs. A fixed number
of states on one side suffices for $3$-EXPTIME. Independently
of that preprint, we give a $2$-EXPTIME criterion based on
ambiguity of a finite automaton of stack returns.
\end{abstract}


\paragraph*{A note on this first version.}
Over the past few weeks, building primarily on the earlier work of
Jan\v{c}ar (FoSSaCS 2014, JCSS 2021) and Jan\v{c}ar and Schmitz
(LICS 2019), we have been exploring the complexity of DPDA equivalence
through an iterative research process involving GPT Astra. We first
obtained an elementary upper bound for the real-time case and then
turned to the considerably more challenging case of unrestricted
$\eps$-moves. The final breakthrough came when GPT Astra recognised
how a result on noncommutative algebraic branching programs in the
paper by Balasubramanian and Majumdar, posted on Hexagon on
30~December 2026, could be used to complete our argument. In view of
this unexpected and very timely connection, we have decided to make
our results available without delay, in their present preliminary
form. We plan to progressively revise the manuscript into a
full-fledged research article, with particular emphasis on clarity,
motivation, and accessibility to a broader theoretical computer
science audience.

\clearpage
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{1.9em}}
\makeatother
\small
\tableofcontents
\endgroup
\clearpage
\section{Introduction}\label{sec:intro}

Can one decide in elementary time whether two deterministic
pushdown automata (DPDAs) accept the same language?
S\'enizergues~\cite{sen} proved decidability,
Stirling~\cite{stirling} gave a primitive recursive upper bound,
and Jan\v{c}ar~\cite[Section~3]{fossacs} placed the problem in
\textsc{Tower}. In that bound the height of the tower of
exponentials grows with the input size.

We prove that \emph{five exponentials suffice}, even with
unrestricted silent moves. The gap to the known lower bound of
$\mathsf{P}$-hardness~\cite[Section~1]{fossacs} remains large.

For deterministic finite automata, one can search for a distinguishing
word in a finite graph of state pairs. The same search for DPDAs
would have to track two unbounded stacks. A single letter can push
a symbol on one stack and trigger forced silent moves ($\eps$-moves)
that remove an arbitrarily large part of the other.

Our search uses one unbounded stack. The key to proving completeness
is to encode \emph{all} shortest distinguishing words in a single
noncommutative polynomial. We then use matrix rank to bound how
far the search must look ahead in each comparison.

\subsection{Results}

A \emph{trace} is a word read by a finite run, regardless of its
final state. We reduce language equivalence to equality of trace
sets in \sref{sec:words}.

Let $s$ be the bit length of the two rule tables and initial
configurations, with all stack words and replacement words given
explicitly. Write $\Exp_0(x)=x$, $\Exp_{j+1}(x)=2^{\Exp_j(x)}$,
and use binary logarithms. We write \etime{j} for deterministic
time $\Exp_j(\poly(s))$.

\begin{theorem}\label{th:main}
Trace equivalence and language equivalence of DPDAs with
unrestricted silent moves are decidable in \etime{5}.
If the two inputs are inequivalent, there is a distinguishing
word of length at most $\Exp_6(\poly(s))$.
\end{theorem}

A word is accepted if some finite run reads it and ends in a
final state, even if a silent move is enabled there. We allow
missing transitions and infinite silent computations.

\begin{theorem}\label{th:state}
Choose either machine and let $p$ be its number of states after
the normalisation in \sref{sec:words}. For some absolute constant
$C$ the decision time is at most $\Exp_3((s+2)^{C2^p})$ and a
shortest distinction, when one exists, has length at most
$\Exp_4((s+2)^{C2^p})$.
\end{theorem}

Both proofs use Balasubramanian and Majumdar's matrix detection
theorem~\cite[Theorem~20]{bm}. See \appref{app:rank} for details
and \sref{sec:conclude} for bounds independent of this preprint.

The state bounds below apply to one machine of our choice. Normalisation preserves the
state count for traces and uses at most $2p_0+O(1)$ states for a
language acceptor with $p_0$ states.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
States after normalisation & Decision time & Distinguishing length\\
\midrule
$p=1$ & \etime{2} & $\Exp_3(\poly(s))$\\
Bounded by a constant & \etime{3} & $\Exp_4(\poly(s))$\\
$O(\log(s+2))$ & \etime{4} & $\Exp_5(\poly(s))$\\
Unrestricted & \etime{5} & $\Exp_6(\poly(s))$\\
\bottomrule
\end{tabular}
\end{center}

The first row follows from \te{th:scalar} independently of~\cite{bm}.
The ambiguity condition in that theorem holds automatically for
$p=1$ and can also hold for unbounded $p$. A second refinement
replaces $p$ in \te{th:state} by a computable parameter based on
paths that separate in time and meet again (\sref{sec:refinements}
and \appref{sec:pattern}).

\subsection{Searching with one stack}

Suppose one machine, the \emph{checker}, reaches the same
configuration on $u$ and $v$. We call this a \emph{collision}.
The checker gives the same answer on $uz$ and $vz$ for every
suffix $z$. If the other machine gives different answers, at
least one of the two words distinguishes the pair. We can thus
continue by comparing two configurations of a single machine.

How can we represent both configurations with one stack? If
$u=xr$ and $v=xs$ with $r,s$ short, we keep the other machine's
configuration after $x$ and store $r,s$ in finite control. The
common prefix $x$ may be arbitrarily long.

A \emph{return} removes a stack cell and everything written in
its place. For each state, top symbol and feasible exit state,
fix a shortest return word. Along a shortest distinction, suppose
$r$ is the first completed return that differs from its prescribed
word $s$. Both expose the same stack suffix in the same state.
All earlier returns followed their prescriptions, so a finite
graph can generate the access $x$ to this cell, and both $r$ and
$s$ have bounded length (\sref{sec:access}).

If $r$ and $s$ are equally short, replacing $r$ by $s$ may simply
give another shortest distinction. Let $n$ be the first length at
which the trace sets differ. Set $f(w)=1$ if only the first
machine reads $w$, $f(w)=-1$ if only the second does, and
$f(w)=0$ if they agree. If $f(uz)\ne f(vz)$ for
\emph{some} suffix $z$ of length $n-|u|$, the new pair first
differs at that shorter length. Otherwise the signed answers
agree for \emph{every} such suffix. This is what we gain by
keeping the whole first differing layer.

Fix a prefix $x$ and a suffix $y$ of a word in this layer,
leaving an interval of length $\ell=n-|x|-|y|\ge0$. Encode
the possible middle words by the noncommutative polynomial
\[
             P_f(x,y)=\sum_{|z|=\ell} f(xzy)\,z .
\]
Substitute a matrix $X_a$ for each letter $a$. The order of
letters matters even for two-letter words, since $X_aX_b$ and
$X_bX_a$ may differ. For each order $d$, the grammars for the
initial trace sets give a bound
$B_d$ such that $P_f(x,y)$ vanishes on all rational $d\times d$
matrices if $\ell>B_d$. The same $B_d$ works for \emph{all}
exterior words $x,y$. This uniformity lets us carry the bound
through useful collisions even as the stack grows (\sref{sec:layer}).

\subsection{From stack levels to matrix rank}

Suppose the search makes no progress within a horizon $L<n$.
Fix the suffix of length $n-L$ of a shortest distinction and
consider all length-$L$ prefixes that give a distinction with
this suffix. Each first exposure of a stack boundary in state
$q$ occurs as early as possible, since an earlier arrival would
give a useful collision. Equally early arrivals have identical
signed answers. Merging them gives a graph with one level per
original stack cell (\sref{sec:widths}).

A \emph{spatial cut} at a stack level sees at most one live vertex
per state, but these vertices can have different arrival times.
A \emph{time cut} after a fixed number of input letters can
intersect many stack levels.

\begin{example}\label{ex:times}
Start with $FX^jY$, with $F$ on top. Two letters pop $F$, one
leading to state $q$ and the other to $r$. In $q$ each $X$ is
popped silently, in $r$ at the cost of one letter. Both moves
preserve the state. The runs first expose $Y$ after $1$ and
$j+1$ letters, respectively. After one letter the first run can
be at $Y$ while the second still has all $j$ copies of $X$.
\end{example}

If two arrivals at a level are far enough apart, we can follow
their continuations in disjoint time intervals. A path in one
interval occupies a vertex at every level needed by the other,
leaving one fewer vertex per level for the induction.

Otherwise, each suitably placed time interval of sufficient length
contains a whole spatial level strictly between its ends. Every
path across the interval passes through that level. Thus the
matrix of path sums factors through at most $p$ vertices.
On substituting $d\times d$ matrices for letters, its rank is
at most $pd$, however many vertices the two time cuts meet.

Divide a long interval into pieces of this kind. With exterior
words fixed along a shortest distinction, the product of the
path matrices gives a nonzero interval polynomial.
By \te{th:detect} some substitution makes it nonzero at an order
$d$ depending on the rank bound and the size of the pieces,
\emph{independently of their number}. We can therefore choose
$d$ first and then take enough pieces to exceed $B_d$.
The interval identity forces the same polynomial to vanish
at order $d$, a contradiction.

Why does the tower have fixed height? Each induction step uses
the preceding horizon to set the length of a piece. The detection
bound grows so slowly with the size of a piece that the double
logarithm of the new horizon is at most quadratic in that of
the preceding horizon, with polynomial dependence on the input
size. Iterating this estimate once per state gives a horizon
bounded by four exponentials (\sref{sec:recurrence}). Enumerating
the bounded words and stack annotations in the search adds the
fifth (\sref{sec:algorithm}).

\subsection{Related work and organisation}

Romanovskii~\cite{Romanovskii} and Oyamaguchi~\cite{Oyamaguchi}
studied the \emph{real-time} case, in which silent moves are
forbidden. The first-order grammar approach to deterministic
equivalence and bisimulation is developed
in~\cite{Jancar,fossacs,jcss}. Jan\v{c}ar and Schmitz~\cite{js}
proved that bisimulation equivalence of first-order grammars is
\textsc{Ackermann}-complete. That setting permits several moves
with the same label. We use determinism both to construct the
comparison graph and to ensure that a chosen word contributes
exactly once to the interval polynomial.

Like the grammar approach, we follow a shortest distinction and
replace parts of it by shorter representatives. Keeping the signs
of all shortest distinctions lets us bound the input lengths
needed to compare stack boundaries while leaving the lengths of
access paths in a finite graph unbounded.

Forejt et al.~\cite{fjkw} use generating functions for unary
probabilistic pushdown automata. Over a general alphabet the
order of letters matters. Our interval identity fixes the two
exterior words exactly and evaluates only the middle word on
matrices.

The use of coefficient matrix ranks to study noncommutative
algebraic branching programs (ABPs) goes back to Nisan~\cite{nisan}.
Balasubramanian and Majumdar~\cite{bm} study equivalence for
deterministic hierarchical state machines. We use their
Theorem~20 on detecting nonzero ABP polynomials. Their Theorem~29
treats homogeneous layered ABPs of bounded width. Our time cuts
can have arbitrarily large width, and successive steps can have
different positive degrees. In \appref{app:rank} we prove the
detection bound we need under a rank bound on each interior step.
Their test for binary DPDAs~\cite[Corollary~35]{bm} concerns
equivalence modulo matrix identities. A test at a fixed matrix
order on an entire series does not by itself give uniform bounds
for intervals with prescribed exterior words.

Sections~\ref{sec:words}--\ref{sec:access} develop the automata
argument. Sections~\ref{sec:widths}--\ref{sec:recurrence} establish
the bound on the part of a distinction that must be inspected.
Section~\ref{sec:algorithm} constructs the search and proves the
two main theorems. The remaining sections give refinements.
The two longer algebraic proofs can be read independently of
the search implementation.

\section{Machines, traces and returns}\label{sec:words}

\subsection{Conventions and normalisation}
The input is a pair of machines $\mathcal A,\mathcal B$.
Use the union $\Sigma$ of their finite input alphabets, leaving
transitions on any added letters undefined. Each machine has a
nonempty finite set $Q$ of states and a finite stack alphabet
$\Gamma$. Its initial configuration is given. Add a permanent
bottom symbol, not used in any rule, below the initial stack.
A configuration $q\alpha$ consists of a state and a stack,
with the top at the left. A \emph{head} $qX$ consists of that state
and the top symbol. A visible rule
\[
                       qX\step{a}r\gamma
\]
replaces $qX\beta$ by $r\gamma\beta$ and reads $a\in\Sigma$.
A silent rule has the same form with $\eps$ in place of $a$.
The block $\gamma$ may be empty. At each head there is
either one forced silent rule and no visible rule, or no silent rule
and at most one rule per letter. Call a head of the latter kind
\emph{stable}. A permanent bottom symbol has no rules. A trace of
$c$ is a word read by a finite run from $c$. The empty word is always
a trace. No final-state or empty-stack condition is imposed.

If a silent computation is forced after the last input letter,
stopping before it, during it or at its end gives the same trace.
This remains true if there is no end.

\begin{lemma}\label{lem:norm}
A DPDA can be transformed in polynomial time into a trace-equivalent
machine with the same states in which every silent rule removes
the top symbol and writes nothing.
\end{lemma}
\begin{proof}
Compute, by least
closure, all heads that can remove their top and its descendants
silently, together with the unique exit state. A silent rewrite
qualifies when its written block can be removed this way, composing
the exits from left to right. Replace each qualifying rule by the
resulting silent pop. The closure is exact by induction on a finite
return computation.

For any other silent head, follow forced rules above a protected
suffix, using the computed pops. A nonreturning head expands to
a block whose first nonreturning child is reached after a sequence
of returning children. If a stable head is reached, say with upper
configuration $rY\delta$, copy its visible rules to the original
head, appending $\delta$ to their replacement words. If a
nonreturning head repeats, the deterministic expansion above it
will repeat forever without reading a letter or reaching the suffix.
Give the original head no moves. Even in this last case the word
read up to that point is a trace. There are at most as many
nonreturning expansions before stopping or repetition as there are
heads. Each expansion adds at most one explicit replacement
word to the unprocessed suffix. Thus the number and length of
the copied rules are polynomial. The silent summaries and the
copied rules simulate the original computation up to its next
visible step, or certify that there is no such step. Induction
on the input length proves the assertion.
\end{proof}

\subsection{From acceptance to traces}\label{sec:final}
For ordinary final-state acceptance take the convention that a
visit to a final state at any time after the last input letter
suffices. Acceptance of the empty word starts at the initial visit.
Use a fresh terminal letter $\#$, a rejecting sink for all ordinary
letters, and a blocked state after $\#$. The aim is to obtain
exactly $\Sigma^*\cup\{x\#:x\text{ is accepted}\}$ as the trace set.

In fact the number of states can be kept at $2p_0+O(1)$ for an
original machine with $p_0$ states in the model above.
Apply the following construction directly to the given acceptor,
before discarding any silent behaviour.
Place a working delimiter above a permanent bottom to represent
an empty original stack. Carry a bit for a final visit since
the last visible step. Initialise it with the initial state's
answer and reset it to the target state's answer on every
successful ordinary letter.
\begin{itemize}
\item For every silently returning head precompute the exit and
the disjunction of final visits up to and including that exit.
The replacement silent pop updates the bit by disjunction.
\item For a silently nonreturning head expand up to a stable head
or repetition, using the returning summaries. A stable outcome
gives a bounded extra suffix of the expanded top. Install its
ordinary-letter rules at the original head with this suffix
appended to the replacement. Missing moves go to the sink.
Offer $\#$ according to the incoming bit and the visits along
the expansion. These decisions are part of the rule table
indexed by the head and the bit.
\item A repeated nonreturning head gives silent divergence.
A finite initial part and one cycle suffice for the visit bit.
All ordinary letters then lead to the rejecting sink and the
same test determines whether $\#$ is available.
\end{itemize}
In the sink consume all ordinary letters and never offer $\#$.
A terminal move goes to the blocked state. The working delimiter
handles an exhausted original stack in the same way as a stable
head with no ordinary moves. In particular no rule on the
permanent bottom is required. Silent summaries are computed by
least closure, and there are at most as many successive nonreturning
expansions before repetition as there are heads. The table and
replacement lengths grow polynomially. The bit is the only additional information carried by
a simulating state. Inductively the bit at each simulated boundary
accounts for exactly the visits since the most recent letter
(or the start). The test at a stable or divergent head includes
the remaining forced part, which proves the claimed description
of the trace set. Deleting the terminal letter from a distinguishing
trace yields a distinguishing input. The first symbol of a trace
may itself be $\#$.

\subsection{Measuring a difference}
Henceforth every silent rule is a pop. Perform all forced pops
initially and after each letter. A missing visible rule means the
word containing that attempted step cannot be read. Write $c\cdot u$
for the resulting stable configuration on success and $\bot$ on
failure. The \emph{menu} consists of the letters with a rule at the
stable head.

A sequence of forced pops is finite because each pop shortens
the stack. In particular every successful computation has a
well-defined stable configuration after its last letter.

Let $\T(c)$ denote the set of traces and write $F_c(w)=1$ if
$w\in\T(c)$, $F_c(w)=0$ otherwise. Set $F_\bot(w)=0$ for every $w$.
In particular $\bot$ differs from a configuration with no moves,
whose answer to $\eps$ is one. For any function $F$ on words let
\[
                 (\dd_uF)(z)=F(uz).
\]
Thus $\dd_u F_c=F_{c\cdot u}$. For a pair of configurations write
$F,G$ for their answer functions, $f=F-G$ and
\[
        n=\ord f=\min\{|z|:f(z)\ne0\},\qquad \min\varnothing=\infty .
\]
A word $z$ with $f(z)\ne0$ is a \emph{distinction}. If
$|z|=n$ we call it a \emph{shortest distinction}.
When $0<n<\infty$ every proper prefix of a shortest distinction
is readable on both sides. Indeed one side reads the whole word
and the two sides agree on shorter words. The last letter witnesses
a menu difference.

We use $n$ to prove that a finite successful search exists
when the inputs differ. The algorithm is not given $n$.

\subsection{First exposure and canonical words}
A return from $qX$ to $r$ removes that occurrence of $X$ and
all its descendants. Stop at first exposure of the suffix below it,
\emph{before} processing that suffix, even if a further silent pop
is forced. A rewrite that writes the same symbol still destroys the
old occurrence. A return to a fixed exit is independent of the suffix.
All return words of a given head together form a prefix code and
determine their exit states. Indeed the run is forced up to the
first exposure and cannot continue above that same boundary
afterwards. Hence two different return words cannot be comparable
in prefix order. A silent head has just the return
$\eps$ to its prescribed state.

Fix a total order on $\Sigma$ and compare words first by length and
then lexicographically (shortlex). A state $r$ is a
\emph{feasible exit} of $H$ if a return to $r$ exists.
Let $v(H,r)$ be the first return
word in this order for a head $H$ and a feasible exit $r$.
We call it \emph{canonical}. There may be other returns of the
same minimum length. Write $\ell(H,r)=|v(H,r)|$ and put
$\ell(H,r)=\infty$ for infeasible exits.

We reserve $p$ for the number of states of $\mathcal A$, the
machine to be retained. Use $p_{\rm all},g_{\rm all}$ for the
total numbers of states and stack symbols in disjoint copies of
both machines. Let $R_{\rm rule}\ge1$ bound their replacement
lengths. The following common bounds will be convenient.
\begin{equation}
 M=(R_{\rm rule}+1)^{p_{\rm all}^2 g_{\rm all}+1},
 \qquad J_0=1+R_{\rm rule}M .
 \label{eq:M}
\end{equation}
Every finite $\ell(H,r)$ is at most $M$. Indeed the return grammar
has variables $[qXr]$. A rule writing $Y_1\cdots Y_j$ in state $s_0$
gives a production with its own letter followed by
$[s_0Y_1s_1]\cdots[s_{j-1}Y_js_j]$, with $s_j=r$.
A silent pop gives an empty production. A shortest derivation of
minimum tree size has no repeated variable on a branch, by replacing
the upper occurrence with the lower one. Bounding the branching and
height proves \eqref{eq:M}. Minimisation by increasing allowed tree
height computes all canonical words in singly exponential time.
For a fixed height bound and production we concatenate the best
child words in the prescribed order, then choose the best result
over all productions. This is valid because shortlex comparisons
are preserved by adjoining common left and right contexts. For
a production with no children the exit is the state reached
directly by the rule. Even explicit enumeration of the intermediate
states in the productions fits the stated time bound.

\begin{example}\label{ex:boundary}
Suppose $qX\step{a}rY$, $rY\step{\eps}t\eps$ and
$tZ\step{\eps}u\eps$. On $qXZ\beta$ the return of the original
$X$ ends at $tZ\beta$ after reading $a$. The boundary under $Z$
is then exposed in state $u$ at the same time. The stable
configuration $qXZ\beta\cdot a$ may be further down the stack.
Both boundary visits matter, although neither need be stable.
\end{example}

\section{What survives a change of pair}\label{sec:layer}
We need more information than the length of one distinguishing
word. Fix $0<n=\ord f<\infty$. The \emph{first differing layer}
consists of all values $f(w)$ with $|w|=n$. Its nonzero entries
are $+1$ and $-1$, recording which side reads the word. For fixed
left and right contexts $x,y$ and $\lambda=n-|x|-|y|\ge0$, set
\begin{equation}
      P_f(x,y)=\sum_{|z|=\lambda} f(xzy)\,z
              \quad\text{in }\Q\langle\Sigma\rangle .
      \label{eq:localpoly}
\end{equation}
The letters in this polynomial do not commute. Given rational
$d$ by $d$ matrices $X_a$, the evaluation of $a_1\cdots a_j$
is $X_{a_1}\cdots X_{a_j}$ in that order. A polynomial is an
\emph{identity in dimension $d$} if every such evaluation is zero.

\begin{theorem}[Uniform interval identity]\label{th:local}
Let $g_0$ be the total number of variables in the two binary
trace grammars of \appref{app:local}, polynomial in $s$. For the
initial pair with finite $n$, at each order $d\ge1$ put
\[
 m=g_0d^2,\qquad r=d(2g_0+2),\qquad B_d=(rm+2)3^m .
\]
Then, for every choice of exterior words $x,y$,
\begin{equation}
       \lambda>B_d \quad\Longrightarrow\quad
       P_f(x,y)\text{ is an identity in dimension }d.
       \label{eq:local}
\end{equation}
\end{theorem}

The proof in \appref{app:local} marks the letters immediately
adjacent to the interval in a derivation tree. It keeps both
exterior words as coefficients, so increasing their lengths does
not increase the dimension of the system of equations.
Only the
original pair will need this theorem. Reapplying it to the stacks
of later comparisons would introduce an uncontrolled dependence
on their heights.

For instance, take $d=1$ and fix both exterior words. After
collecting the commutative monomials, the sum of the signs in
every class of words with the same letter counts must vanish
if the interval is long enough. Every nonzero entry then has
an opposite entry in that class. Matrix tests also distinguish
some changes of order. The polynomial $ab-ba$ vanishes for
scalars but not for $X_a=E_{12}$ and $X_b=E_{21}$.

\subsection{Collisions on the checking side}
Call the side with function $G$ the \emph{checker}. Suppose two
words $u,v$ with $0<|u|$ and $|v|\le |u|$ lead to the same
configuration of the checker. Using a signed layer gives the
following equality of functions.
\begin{equation}
     f'=\dd_u F-\dd_v F=\dd_u f-\dd_v f .
     \label{eq:jump}
\end{equation}
We call this a \emph{collision}. In an actual proof we certify the
collision by reaching the same stack boundary in the same state
or by the return rule below. If $f'$ is nonzero, the original
two functions differ. This implication is valid regardless of
the lengths and without knowing $n$.

\begin{definition}\label{def:useful}
A change of pair by \eqref{eq:jump} is \emph{useful} at finite
level $n$ if $|u|\le n$ and $\ord f'=n-|u|$. Usefulness is a
condition in the completeness proof only.
\end{definition}

\begin{lemma}[Transport of the first layer]\label{lem:transport}
Assume \eqref{eq:local} for $f$ with given $d,B_d$. A useful
change of pair preserves \eqref{eq:local} with those same numbers
and with the new first length. The same holds for taking the
common derivative by a prefix of a shortest distinction, and for
interchanging the two sides.
\end{lemma}
\begin{proof}
Put $a=|u|$. Both terms on the right of \eqref{eq:jump} vanish
at lengths below $n-a$. At length $n-a$ the second term is
identically zero if $|v|<a$. In that case the new polynomial for
contexts $x,y$ is $P_f(ux,y)$. If $|v|=a$ it is
$P_f(ux,y)-P_f(vx,y)$. Usefulness identifies this as the first
layer. In both cases the length of the variable interval is
unchanged. A common derivative just adds a left context, and
interchanging sides negates the polynomial.
\end{proof}

\shorthead{What a failed attempt tells us.}
Write $a=|u|$. If $u$ starts a shortest distinction, a shorter $v$ leading to
the same checker configuration always gives a useful change.
For equally long $u,v$, a change is useful exactly when the rows
\[
             \big(f(uz)\big)_{|z|=n-a},\qquad
             \big(f(vz)\big)_{|z|=n-a}
\]
differ. A collision of configurations alone need not help.
For example, the two entries for a particular $z$ could both
be one. The conclusion when \emph{no} useful change is available
is stronger than agreement on the one suffix we started with.
The whole rows must coincide.

\section{Forcing a quick return or a useful comparison}\label{sec:access}
Our first task is to extract a collision with short pending
words even when it takes a long time to reach the place where
they are to be read. The checker's stack below that place can
be completely unknown. We first
describe two finite objects that depend only on the rules.

\shorthead{Return pairs.}
At a stable head $K$ take a visible rule and follow it by the
canonical returns of all the cells written by the rule, choosing
feasible intermediate exit states. Let $r$ be the resulting word
and $q$ its exit. Set $s=v(K,q)$. If $r\ne s$, record $(K,r,s)$.
Then $s$ precedes $r$ in shortlex order, and
$1\le |s|\le |r|\le J_0$.

\shorthead{Access inside a single cell.}
Make a finite graph on stable heads. To reach a child of a
visible rule, emit the letter of the rule followed by the
canonical returns of all preceding children, specifying their
exits. Go to the chosen child in the state so obtained, provided
its head is stable. A child with a silent head has no descendants
and can be passed by its empty return. Paths from $H$ to $K$,
including an empty path when $H=K$, give a regular language of
access words $z$. They never use the suffix below the starting
cell. Under every such suffix the run indeed reaches $K$.
For the converse description, the path to a visited cell in a
run is obtained by taking its ancestors in order, provided each
completed earlier sibling returned canonically.

At a common prefix $x$ with checker head $H$, we look for an access
$z$ to $K$ giving one of the following conclusions.
\begin{enumerate}[label=(\roman*)]
\item both sides read $xz$ and their menus there differ,
\item both sides read $xz$, and a recorded pair $(K,r,s)$ gives
a change of pair by $u=xzr$, $v=xzs$.
\end{enumerate}
In (ii) the checker returns to exactly the same configuration
on the two words. The new stored configuration is the other
side just after $xz$, with pending words $r,s$. We say we have
\emph{progress at $x$} if (i) is possible or (ii) is possible
with a useful change. There is no length bound on $z$.

\begin{lemma}[A return forced by the absence of progress]\label{lem:fast}
Suppose $x$ is a proper prefix of some shortest distinction.
If there is no progress at $x$, then on \emph{every} shortest
distinction extending $x$, the checker completes the top cell
present after $x$, and the return has minimum length to its
actual exit. In particular it costs at most $M$ letters.
\end{lemma}
\begin{proof}
Assume there is a violating continuation. Choose the shortlex
first $w$ of length $n-|x|$ with $f(xw)\ne0$ on which the cell
either never returns or returns by a word longer than a shortest
one to that exit. Consider only the execution inside this cell,
up to and including its first return if it occurs.

Find the first completed return different from the canonical
one to its exit. In a tie take a descendant before an ancestor.
If there is such an event, write $w=zrt$ where $r$ is that
return. Earlier siblings along the path and the children of
the returning cell have all returned canonically. Thus $z$ is
an access as above and $(K,r,s)$ is recorded. In particular
$xz$ is a common proper prefix. Replacing $r$ by $s$ leaves the
checker's answer unchanged. If it changes the other answer on
the remaining $t$, we have a useful change by \eqref{eq:jump},
contrary to assumption. Otherwise $f(xzst)=f(xzrt)\ne0$.

The case $|s|<|r|$ contradicts shortestness. If the lengths
agree, the chosen cell must be a proper descendant. Otherwise the
outer return would already be shortest to its exit, contrary to
the choice of $w$. The outer boundary cannot be exposed before
this descendant returns. Replacing $r$ by $s$ restores the same
state and stack at the same time, so all immediately forced pops
also agree. The outer return therefore still has the same time and
exit, or still does not occur. This gives a lexicographically
earlier violating continuation, a contradiction.

If no such event occurs, a completed outer return would be
canonical. Hence the checker is still inside the cell just
before the last letter. The access to that visit has the
required form. Its menu differs from that on the other side,
giving (i).
\end{proof}

The choice among \emph{violating} continuations is essential.
The first shortest distinction without this restriction could
use a quick return and say nothing about the other rows.
A return that is shortest to its exit may still differ from the
canonical one. The conclusion of \lema{lem:fast} allows all
such ties.

\begin{lemma}[First comparison]\label{lem:first}
When the checker's starting stack is explicit, a regular access
allowing canonical returns through an initial segment of that
stack suffices for a menu difference or a useful recorded pair
whenever the inputs differ.
\end{lemma}
\begin{proof}
Take the shortlex first distinction. Up to the last common
visit, consider the first noncanonical completion, with the
same tie convention as above. If present, replacing its return
by the canonical one yields an earlier word and hence no
distinction. The other side must therefore change its answer.
If absent, use the last common visit. In either case every
earlier initial cell and every earlier sibling on the ancestry
has returned canonically. The initial segment is generated by
a finite graph of positions in the explicit stack and states,
followed by the single-cell graph. The bottom is included as
a possible final visit.
\end{proof}

\begin{example}[A change of pair with a long access]
Suppose the checker has the rules
$qX\step{a}qXX$, $qX\step{b}q\eps$ and $qX\step{c}q\eps$,
where $b$ precedes $c$. The first child of the $a$-rule can
be entered any number of times, so an access may be $a^j$ with
no a priori bound on $j$. A collision using $a^jc$ and $a^jb$
leaves only $c,b$ to be read from the configuration reached
by the other machine on $a^j$. A different recorded pair is
$abb,b$. Both pairs have the same kind of certificate, but the
second replaces a return by a strictly shorter one.
\end{example}

\section{The graph left by a failure of progress}\label{sec:widths}
After the first useful collision both configurations are on
$\mathcal A$. We now consider any such pair, obtainable by useful
changes from the input. We can choose either of the two as the
checker. Fix an integer $L\ge1$ (the \emph{horizon}) and assume that
the first difference has finite length $n>L$. We shall choose
$L$ using only the two input machines. The graph constructed
below is used to prove that our search is complete.
Select a suffix $y$ of length $n-L$
such that
\begin{equation}
                   P=P_f(\eps,y)=\sum_{|u|=L} f(uy)\,u\ne0 .
                   \label{eq:P}
\end{equation}
For example, take $y$ from any shortest distinction. A prefix of
a word in the support of $P$ will be called \emph{active}. The
checker has a stack $X_1\cdots X_m$ at this comparison, including
the bottom. Call these cell occurrences old.

Suppose that neither of the following ways of making progress
is available.
\begin{enumerate}[label=(\alph*)]
\item progress as in \sref{sec:access} at any active prefix
of length less than $L$,
\item a useful collision with $|v|\le |u|\le L$ where $u,v$
first expose the same suffix of the old stack in the same state.
\end{enumerate}
The second test may cross several old cells at once. In (b)
first exposure is measured from the beginning of the comparison
and stops before any action on the suffix. This convention is
also used at intermediate boundaries of a silent chain.

\subsection{What is fixed at a boundary}
For a boundary just above $X_i$ and an arrival state $q$, let
$\tau_i(q)$ be the minimum number of letters for first exposure
there in state $q$, or $\infty$ when impossible. At $i=1$ the
starting state has value zero and all others value $\infty$.
First exposure gives the recurrence
\begin{equation}
   \tau_{i+1}(q)=\min_r\big\{\tau_i(r)+\ell(rX_i,q)\big\}.
   \label{eq:time}
\end{equation}
This minimum ranges over arbitrary inputs to the checker,
without a restriction involving the other machine.

\begin{lemma}\label{lem:arrival}
If neither (a) nor (b) is available, every active arrival at
$(i,q)$ by time $L$ occurs at time $\tau_i(q)$. All words arriving
there at that time have the same row of answers of $f$ on the
remaining length $n-\tau_i(q)$. Each old cell first exposed before
time $L$ on a word $uy$ with $f(uy)\ne0$ returns by a shortest
word to its exit, allowing the use of letters of $y$.
\end{lemma}
\begin{proof}
A shorter arrival would give (b) by comparison with the active
one. Two distinct rows at the same time would also give (b).
At time zero there is only one word. Silent cells return at
once. For a stable cell apply \lema{lem:fast} at its arrival.
\end{proof}

\subsection{One layer per original cell}\label{sec:stack}
We describe a directed graph computing $P$. The construction uses
the unknown first layer in its proof. The search algorithm will
never have to construct this graph.

At level $i$ keep a vertex for each state $q$ reached at that
boundary on a supported word before $L$. Give the vertex time
$\tau_i(q)$. The time of an additional finished vertex is $L$.
There are at most $p+1$ vertices per level. At a live vertex
with time $t$ consider the set of words of length $L-t$ still
to be read up to the end of the variable part in \eqref{eq:P},
each with its nonzero sign. This signed set is independent of
the incoming word, by \lema{lem:arrival}.
\begin{itemize}
\item If the current cell returns strictly before $L$, put its
return word on an edge to the corresponding exit vertex at the
next level. Include each such word once, over all the possible
continuations. A silent return contributes an empty label.
\item If time $L$ falls inside the return or at its end, put the
part read up to $L$ on an edge to the finished vertex at the
next level. Give this edge the sign of the completed coefficient.
Keep each label once. A finished vertex has no successors.
\end{itemize}
All outgoing labels from a vertex are distinct and form a prefix
code. In particular, a completed return strictly before $L$
cannot be a prefix of a truncated return in the second case.
Their lengths are the differences of endpoint times, between zero
and $M$. A completed return may be one of several equally short
words. Replacing a prefix by another incoming word cannot create
a spurious continuation, because the entire remaining rows agree.
Conversely each supported word follows a unique path, by first
exposure. A supported path cannot reach a blocking head before
time $L$, since $n>L$ and it extends to a shortest distinction.
We call the resulting trimmed graph a \emph{comparison graph}.
Its signed path sum is exactly $P$. The only signs different
from $+1$ can occur on entry to a finished vertex.

\shorthead{What is inherited by a subproblem.}
In statements about graphs we write $H$ for the common final
time (here $H=L$). Write $\tau(v)$ for the time at a vertex.
Trim to complete paths, fix a path to $v$ at time $a<H$, and keep
all its continuations. Fixing the word of this path selects precisely
those continuations. A first alternative edge would have to be
comparable in prefix order with the prescribed edge. A forced
empty edge gives no alternative either. The same argument proves
uniqueness of the complete path spelling a given word.
For a polynomial $P$ of degree $H$ supported on words of that
length, put
\[
 P[x,z]=\sum_{|u|=H-|x|-|z|} [xuz]P\,u ,
\]
where $[w]P$ denotes the coefficient of $w$. Thus for the graph
of \eqref{eq:P}, $P[x,z]=P_f(x,zy)$. We can fix any particular
access to a vertex and any final segment of a complete word
through it. If the segments do not overlap, the interval left
between them gives a nonzero polynomial. By \lema{lem:transport}
it is an identity at each order $d$ for which its degree exceeds
the original $B_d$. An arbitrary deletion of paths could destroy
this identity, even if it preserves a chosen distinguishing word.

\section{Counting positions on the stack}\label{sec:count}

The number of old cells removed in a single silent phase need
not be bounded by a function of $s$. We count only the positions
at which some run may need to read a letter. The same count will
bound the size of one piece of the comparison graph and the
amount of information needed for bounded simulations.

Consider a vector of $p$ costs in $\{0,1,\ldots,T,\infty\}$.
In one update each finite source of cost $x$ is of one of two types.
\begin{itemize}
\item A silent source sends $x$ to just one destination.
\item A stable source sends only costs strictly larger than $x$.
It may send several, or none.
\end{itemize}
At each destination keep the minimum and replace values above $T$
by $\infty$. An empty minimum is $\infty$. A step is \emph{marked}
if it has a stable source of finite cost. The destination labels may
be permuted freely between successive updates.

\begin{lemma}[Sorted costs]\label{lem:cost}
There are at most
\begin{equation}\label{eq:N}
                  \NT(p,T)=\binom{T+p+1}{p}-1
\end{equation}
marked steps, regardless of the initial vector or the number of
unmarked steps.
\end{lemma}
\begin{proof}
Sort the costs in nondecreasing order with multiplicities. At an
unmarked step the number of entries at most $h$ cannot increase for
any finite $h$. At a marked step let $m$ be the least cost of a
finite stable source. For each $h\le m$ every destination at most $h$
must have received a silent contribution from a source of cost at most
$h$. Each such source contributes to at most one destination. At
$h=m$ at least one source is stable, so the count decreases strictly.
Thus the sorted vector increases lexicographically at every marked
step and never decreases. There are exactly $\binom{T+p+1}{p}$ sorted
vectors, including the all-infinite vector.
\end{proof}

\shorthead{Application to a stack.}
For a word of old stack occurrences, start with all state costs zero.
At a cell $X$ the update is
\[
   c'(r)=\min_q\{c(q)+\ell(qX,r)\},
\]
with the stated cap. Here $\ell$ is the length of a shortest first
return to the indicated exit, and is infinite for a missing return.
A forced silent pop has a unique exit. At a stable head every return
costs a positive number of letters. Consequently \eqref{eq:N} bounds
the number of positions at which a stable head can be exposed within
$T$ letters from \emph{any} starting state. This includes a blocking
delimiter if it is reachable. Costs describe first exposures,
including those in the middle of silent normalisation.

\begin{example}
For $p=2,T=1$ the five strict changes can all occur, in the following order.
\[
 (0,0)\to(0,1)\to(0,\infty)\to(1,1)\to
 (1,\infty)\to(\infty,\infty).
\]
In particular a coordinate can come back from infinity. Tracking
the sum of finite costs or a single named state would miss the
monotonicity.
\end{example}

\begin{proposition}[Sharpness for actual deterministic tables]\label{pr:sharp}
For each $p$ one fixed popping automaton attains \eqref{eq:N} on
suitable old stack words for every $T\ge0$.
\end{proposition}
\begin{proof}
Use states $1,\ldots,p$, letters $a_1,\ldots,a_p$, stack symbols
$X_1,\ldots,X_p$ and a blocking bottom. On $X_j$, states $i<j$
pop silently to $i$. State $j$ pops on $a_k$ to $k$ for every
$k\ge j$. All other moves on $X_j$ are absent.

Starting with the zero vector, let $j$ be the last finite coordinate
of the current vector in state order and append $X_j$ to the word
being built from the top down. If this coordinate is $x$, the new
vector keeps the first $j-1$ entries and sets the remaining entries
to $x+1$, capped at infinity. This is precisely the lexicographic
successor among sorted vectors. At $(T,\infty,\ldots,\infty)$
the same rule chooses $X_1$. Its proposals all cost $T+1$, so
the next vector is all infinite. Stop at this point. Each chosen
cell is marked because state $j$ is stable at finite cost.
The permanent bottom contributes no further mark. The transition
table is independent of $T$. Only the initial stack word varies.
\end{proof}
This sharpness statement concerns the union over all starting
states on arbitrary old words. It gives no lower bound for
equivalence.

\begin{corollary}\label{lem:count}
From a fixed vertex of a comparison graph, at most
$N_T=\NT(p,T)$ descendant levels contain a vertex emitting
a nonempty edge whose source time is within $T$ letters of
the starting time.
\end{corollary}
\begin{proof}
Keep live descendants within budget, subtract the starting time
and pad each level with infinities. Each retained successor has
a retained predecessor. All proposals for a given successor
assign it the same time. Empty edges are forced and positive
edges have positive increments. This gives exactly the updates
of \lema{lem:cost}, omitting finished vertices and appending
an empty level when necessary.
\end{proof}

\section{Rank across a time interval}\label{sec:slab}

\subsection{Polynomial matrices and the detection theorem}

An \emph{algebraic branching program} (ABP) is a finite directed
acyclic graph with a designated source and sink and affine linear
edge labels over $\Q$ in noncommuting letters. It computes the
sum, over all source-to-sink paths, of the ordered products of the
labels along the path. Size means the number of vertices.
Constants are allowed. A polynomial is homogeneous of degree $h$
if every monomial with nonzero coefficient has length $h$.
Zero is allowed at every specified degree.

For a polynomial matrix $G$ define the normalised ranks
\[
  \rho_e(G)=\frac{1}{e}\max_{X_a\in\Q^{e\times e}}\rk G(X),
  \qquad
  \rho_\infty(G)=\sup_{e\ge1}\rho_e(G).
\]
Each entry of $G$ gives a block of size $e$ in $G(X)$. A
product through $w$ coordinates has normalised rank at most $w$
at every order. The following result also covers products whose
individual factors have many coordinates.

\begin{theorem}[Detection across time intervals]\label{th:detect}
Let $G_1\cdots G_j$ be a nonzero scalar product of polynomial
matrices. In each factor the entries are homogeneous of the same
positive degree, which may depend on the factor. All intermediate
dimensions are at most $S\ge2$ and every entry of every factor
has an ABP of size at most $S$. Suppose $\rho_\infty(G_i)\le W$
for $1<i<j$, where $W\ge1$. There is a nonzero evaluation of the
product on rational matrices of a common computable order
$D(W,W,S)$, with
\[
   \log D(W,W,S)=O\big(W(W+1+\log\log(S+4))^2\big).
\]
In particular this order is independent of $j$.
\end{theorem}

The proof in \appref{app:rank} works with a more general statement
in which the rank target can differ from the bound on the rank
of each step. The use of the size $S$ inside a double logarithm
is important. Even a polynomial dependence of $\log D$ on $S$
would give a substantially worse recurrence below.

\subsection{A pair of separated arrivals}

Fix a vertex $v$ of time $a<H$ and consider all its descendants.
For $a<b\le H$, the width is the maximum over levels of the number
of descendants of $v$ of time strictly below $b$, including $v$.
Let it be at most $w\le p$. No path is deleted on reaching $b$.

We will apply the following observation with $K$ equal to the
length needed at width $w-1$.
Suppose two vertices at one descendant level have times $s_1,s_2$
with
\begin{equation}\label{eq:pair}
              s_1+K\le s_2,\qquad s_2+K\le b,\qquad K\ge1.
\end{equation}
For $i=1,2$ take the last level $m_i$ attainable from the respective
vertex at a time below $s_i+K$, over \emph{all} its continuations.
If $m_i\le m_{3-i}$, one path realising $m_{3-i}$ supplies a vertex
on every level counted from vertex $i$. Its times belong to
$[s_{3-i},s_{3-i}+K)$, disjoint from $[s_i,s_i+K)$. Thus the entire
subproblem from vertex $i$ has width at most $w-1$ up to $s_i+K$.
Equality of the last levels causes no difficulty. Notice that
we have only bounded the width up to a time. Every continuation
of the chosen vertex still belongs to the graph.

\subsection{When there is no separated pair}

Suppose \eqref{eq:pair} never occurs. Delete forced empty chains
and expand each positive word into its own chain of letters, with
private interior vertices. A completed chain follows all forced
pops before the next letter. Carry the sign on the last letter.
We call the path matrix from time $t$ to time $t+R$ the
\emph{transfer}. Its entries are polynomials in the noncommuting
letters. In what follows set
\begin{align}
 R&=K+M,\qquad A=(\sigma+1)^{M+1},\qquad \sigma=\max(1,|\Sigma|),
 \nonumber\\
 N&=p\,\NT(p,R+M+K),\qquad
 S=\big(2+(1+MA)N\big)^2 . \label{eq:slab}
\end{align}
Here $A$ bounds the number of distinct outgoing words.
At a time cut we keep vertices about to emit and private vertices
inside words. The effect of traversing a forced empty chain is
incorporated into the preceding transition or into the initial
vertex. Different letter edges with the same endpoints can be
kept as parallel edges or summed. The transfer from $t$ to $t+R$
is homogeneous of degree $R$.

\begin{lemma}[Size and rank of one transfer]\label{lem:slab}
Suppose no pair satisfies \eqref{eq:pair}. For $a\le t$ and
$t+R\le b-K$, both endpoint dimensions and the ABP size of each
entry are at most $S$. On $e\times e$ matrices the transfer has
ordinary rank at most $we$.
\end{lemma}
\begin{proof}
\emph{Size.} Take the earliest level where a time is at least $t-M$,
using the level of $v$ if $t-M\le a$. The maximum there is at most
$t$ by the increment bound. The minimum is greater than $t-M-K$
by the absence of \eqref{eq:pair}. An edge starting strictly earlier
in space would end before $t$. All emitting vertices needed for
the interval are therefore on or after this level.

Keep on these levels only times at most $t+R$. Shift their origin to
$t-M-K$ and pad each level with infinities to length $p$. Each
next-level vertex has a predecessor in range. For a common endpoint
all proposals have the same time. A forced empty edge has one child
and an emitting vertex has only positive increments. Thus these are
exactly updates of the kind in \lema{lem:cost}, with budget $R+M+K$.
At most $\NT(p,R+M+K)$ levels have an emitter in range. One may
append an empty level for the last update. There are at most $N$
emitters. Even charging every outgoing chain in full, including
chains straddling either endpoint, gives the bound in
\eqref{eq:slab}. A constant initial row or final column uses at most
two extra vertices for a scalar entry.

\emph{Rank.} Use a different level, the first one where the maximum
time is at least $t+K$. All predecessor times were strictly below
$t+K$, so the maximum here is at most $t+K+M-1=t+R-1$. A minimum
at most $t$ would give \eqref{eq:pair}. Hence every vertex on this
level lies \emph{strictly} inside the time interval. There are at
most $w$ such vertices.

For a temporal path between the given endpoints, restore the forced
chains at their original locations. The path extends at both ends
by trimming, and passes through precisely one vertex $u$ on the
chosen level. This assertion is independent of the extension because
both time inequalities are strict. A private endpoint records the
particular edge and the position in its word. If $u$ was suppressed,
the forced chain places it uniquely. Let $B_{iu}$ sum the left
pieces and $C_{uj}$ the right pieces. Every left piece to $u$
concatenates with every right piece from $u$. This gives the
polynomial identity
\[
                     T_{ij}=\sum_u B_{iu}C_{uj}.
\]
It counts paths with their signs and multiplicities, even when
different paths spell the same part of a word. The degree of
$B_{iu}$ can depend on $u$. At order $e$ the inner dimension is
at most $we$, which proves the assertion.
\end{proof}

\begin{example}[A factorisation with unequal inner degrees]
Suppose the two states at a level inside a transfer of length six
are reached after two and four letters respectively. With a single
initial and a single final coordinate the factorisation has the
form $B_1C_1+B_2C_2$, with degrees $(2,4)$ for the first pair and
$(4,2)$ for the second. Its two summands have equal total degree.
The cut that justifies the factorisation need not be a time cut,
as Figure~\ref{fig:cuts} illustrates.
It is the product of \emph{whole} time transfers to which we apply
\te{th:detect}.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.65cm,y=0.82cm,>=stealth, every node/.style={font=\small}]
 \fill[blue!5] (-.15,1.66) rectangle (6.15,2.34);
 \foreach \y in {0,1,2,3,4}{
   \draw[gray!45,thin] (0,\y)--(6,\y);
 }
 \foreach \x in {0,1,2,3,4,5,6}{
   \draw[gray!35,thin] (\x,0)--(\x,4);
   \node[above] at (\x,4.12) {$\x$};
 }
 \node[left,align=right] at (-.18,4.42) {time};
 \node[left] at (-.18,4) {start};
 \node[left,ink] at (-.18,2) {level $i$};
 \node[left] at (-.18,0) {end};
 \draw[link,densely dashed,thick] (3,-.25)--(3,4.08);
 \foreach \a/\b/\c/\d in {0/4/1/3,1/3/2/2,2/2/4/1,4/1/6/0,
                            0/4/2/3,2/3/4/2,4/2/5/1,5/1/6/0}
    \draw[->,ink,line width=.9pt,shorten >=2.6pt]
       (\a,\b)--(\c,\d);
 \foreach \x/\y in {0/4,1/3,2/3,2/2,4/2,4/1,5/1,6/0}
    \fill[ink] (\x,\y) circle (2.1pt);
 \node[above left,ink] at (2,2) {$u_1$};
 \node[below right,ink] at (4,2) {$u_2$};
 \node[below,link] at (3,-.25) {time cut};
\end{tikzpicture}
\caption{Two paths in a transfer. Spatial levels run downwards.
The highlighted level contains $u_1$ at time two and $u_2$ at
time four. The dashed cut at time three intersects one path
after this level and the other before it. Each path factors at
a vertex on the highlighted level.}
\label{fig:cuts}
\end{figure}

\section{Choosing the horizon}\label{sec:recurrence}

At each stage we choose a matrix order and a threshold for that
particular order. The graph has final time $H$ and its signed
polynomial is nonzero. We use the identities for $P[x,z]$ described
at the end of \sref{sec:widths}.

\begin{theorem}[Using the entire list]\label{th:ind}
Take $H_0=1$. At stage $w=1,\ldots,p$ put $K=H_{w-1}$, compute
$R,S$ from \eqref{eq:slab}, and set
\begin{equation}\label{eq:rec}
   d_w=D(p,p,S),\qquad
   \ell_w=R\big(\lfloor B_{d_w}/R\rfloor+1\big),\qquad
   H_w=\ell_w+K .
\end{equation}
In a nonzero comparison graph satisfying the identities for the first
$w$ orders, no vertex $v$ at time $a$ has width at most $w$ up to
$b\le H$ with $b-a\ge H_w$.
\end{theorem}
\begin{proof}
At width zero $v$ itself is an obstruction. At positive width a pair
as in \eqref{eq:pair} would yield the smaller-width subproblem of
length $K$ by the choice of the earlier last level. A fixed prefix
to that vertex retains all its continuations and all needed
identities. The induction hypothesis rules this out.

Take any complete word through $v$. Fix its prefix to $v$ and its
suffix after $a+\ell_w$. The remaining polynomial is nonzero by
uniqueness of the complete path. All successive time intervals of
length $R$ within this segment have endpoints at most $b-K$.
Use \lema{lem:slab}. The initial row selects the starting vertex
after forced pops, and the final constant column records the signed
coefficient of the prescribed suffix at each last temporal state.
Absorb them in the first and last steps, even if there is just one.
There is no need to build an ABP for the fixed suffix. Every step
has the size bound $S$ and every interior transmission has rank at
most $w$. The scalar product is therefore detected at order $d_w$
by \te{th:detect}. Its degree $\ell_w>B_{d_w}$ contradicts the identity
at precisely this order.
\end{proof}

In particular, at $H=H_p$ the source with $a=0,b=H_p$ gives a
contradiction. The finished vertices never count. In the proof
a pair of separated arrivals reduces the geometric parameter $w$.
In the other case we always use $p$ in the algebraic bound. This
distinction will be useful when the spatial induction terminates
after fewer than $p$ stages.

\subsection{The height of the exponential tower}
Write $q_w=1+\log\log(H_w+4)$. Here $p,g_0,\sigma$ and
$\log(M+2)$ are polynomial in $s$. By \eqref{eq:N} and
\eqref{eq:slab},
\begin{align*}
 \log S&=O\big((p+1)\log(K+M+p+4)+(M+1)\log(\sigma+1)\big),\\
 1+\log\log(S+4)&\le q_{w-1}+\mathrm{poly}(s).
\end{align*}
By Corollary~\ref{cor:D},
$\log d_w=O(p(q_{w-1}+\mathrm{poly}(s))^2)$.
Furthermore
\[
 \log\log(B_d+4)=O(1+\log(g_0+2)+\log d),\qquad
 H_w\le B_{d_w}+2K+M .
\]
Consequently one polynomial $P(s)\ge2$ suffices for all stages in
\[
             Q_w\le P(s)Q_{w-1}^2,\qquad Q_w=q_w+P(s).
\]
Taking another logarithm and summing the geometric series gives
\[
   \log Q_p
   \le 2^p\log Q_0+(2^p-1)\log P(s)
   =O(2^p\log(s+2)).
\]
Thus $H_p\le\Exp_2((s+2)^{C2^p})$. For general polynomial $p$,
$2^p\log(s+2)$ is singly exponential, $Q_p$ doubly exponential,
and the two logarithms inside $q_p$ give a fourth exponential
for $H_p$. Another way to see the count is to write
$Z=(s+2)^{C2^p}$. For bounded $p$ this is polynomial, for
$p=O(\log(s+2))$ it is at most singly exponential, and for
polynomial $p$ it is at most doubly exponential. Two more
exponentials bound the horizon in each case.

All parameters are computed before the search. In particular
$S$ at a stage depends only on the preceding scale $K$ and
the input parameters. The algorithm needs only the numbers
in these estimates. It does not evaluate the distinguishing
polynomial or find a matrix substitution.

\section{A decision procedure with one physical stack}\label{sec:algorithm}

We now turn the argument about shortest words into a finite
description of a search. This step matters for the complexity
bound. The horizon limits a comparison made at a single stage.
It does not bound the number of stages of a successful search
or the length of an access inside one cell.

\subsection{The search rules}\label{sec:machine}

Take $L=H_p$ from \eqref{eq:rec}. We search for a proof of
\emph{inequivalence}. Initially the physical stack holds the initial
configuration of $\mathcal A$, stabilised by forced pops. The
checker $\mathcal B$ has its explicit initial stack. Generate an
access in the finite graph of \lema{lem:first}, simulating the
generated letters on $\mathcal A$. If a letter cannot be read,
the access itself distinguishes the machines. Otherwise test for
a menu difference at the target, or choose a recorded return
pair there. A menu difference is a success. In the latter case
keep the physical configuration just reached, with the return
pair as two pending words. All subsequent simulations are on
$\mathcal A$.

After the initial access, store a single stable configuration $c$
and two words $u_0,v_0$ of length at most
$J=\max(L,J_0)$. They represent $c\cdot u_0,c\cdot v_0$.
If exactly one of the two words can be read, report a difference.
If neither can be read, discard this branch. If both succeed,
allow either orientation. The search has
the following options.
\begin{enumerate}
\item Guess a word of length at most $L$ and report success if exactly one derivative can read it.
\item On the checker try two words $u,v$ as in (b) of \sref{sec:widths} with
$0<|u|\le L$, $|v|\le|u|$. Verify the same first exposure
and exit. Execute only the retained side's pending word on $c$.
Its result is the new $c$, with pending words $u,v$.
\item Guess a common prefix of length less than $L$. Check the
checker head $H$ after its pending word and this prefix.
Choose a target head $K$. Generate any access inside $H$ to $K$
in the graph of \sref{sec:access}. On the physical stack execute
the retained side's pending word, the guessed prefix and the
generated access, requiring success. Test the menu against $K$,
or choose a recorded pair at $K$. In the latter case the physical
stack is already the new $c$ and the pending words are the
recorded pair.
\end{enumerate}
An unsuccessful test may abandon its branch. The choices in
these rules are existential. Even a branch that follows a cycle
forever does not give a proof of inequivalence.

\begin{proposition}[Correctness of the search]\label{prop:search}
A finite successful branch exists if and only if the two
initial trace sets differ.
\end{proposition}
\begin{proof}
\emph{Soundness.} Direct tests and menu differences certify real
differences. In option~2 the two first exposures identify the
same state and the same untouched suffix. In option~3 the finite
access graph certifies the head $K$ independently of the suffix
at $H$. Both recorded returns from $K$ leave the checker in
the same configuration. The same holds for the first comparison.
In every case \eqref{eq:jump} lifts a difference back to the
preceding comparison. More explicitly, given a distinguishing
continuation for the new pair, at least one of the two proposed
prefixes followed by this continuation distinguishes the old
pair. This argument also covers an undefined derivative.

\emph{Completeness.} If the inputs differ, \lema{lem:first}
gives a menu difference or a useful collision. In the latter
case both new derivatives belong to $\mathcal A$, with the
convention about failure in \sref{sec:words}. If exactly one
failed we are done. If both succeeded, \lema{lem:transport}
preserves all the interval identities for the orders in
\eqref{eq:rec}, each with its own threshold.

Now suppose the current difference has finite order $n$.
For $n\le L$ the direct test suffices. For $n>L$ choose the
suffix in \eqref{eq:P}. If neither (a) nor (b) of
\sref{sec:widths} is available, we obtain a comparison graph
with final time $L$, contradicting \te{th:ind} at the source.
Case (a) is covered by option~3 and case (b) by option~2.
Thus the search can succeed directly or make a useful change,
strictly decreasing the remaining finite order. Induction proves
the claim. In particular no branch has to test that a choice is
useful, that a word is shortest, or that a polynomial vanishes.
\end{proof}

\subsection{Looking into an unbounded stack}\label{sec:annotation}

The outstanding implementation problem is to test the pending
words without destroying the stored configuration. A test may
remove arbitrarily many old cells by forced pops. We give an
annotation that can be maintained when the physical stack is
rewritten. Its size, including the cost of constructing it, will
be used in the time estimate.

Set $T=3J+2$. This covers the pending word, the bounded test
word or prefix and a possible menu query. For a suffix $\alpha$
of the physical stack run the cost update of \sref{sec:count}
on its old symbols from top to bottom, initially allowing every
state at cost zero, and capping at $T$. A position is marked
when a stable head there is reachable within this budget.
In particular a position with a blocking head can be marked.
Store the marked symbols in stack order. For each intervening
gap, including the two end gaps, store the partial map on all
states obtained by crossing the entire gap using only silent
pops. Its value is undefined if this is impossible. The empty
gap has the identity map. A gap map records even those states
that were unreachable in the cost update for this suffix.

\begin{lemma}\label{lem:summary}
The summary of $X\alpha$ is computable from $X$ and the summary
of $\alpha$. The summary permits the bounded tests in the
search rules, including the common first-exposure test.
\end{lemma}
\begin{proof}
\emph{Prepending one cell.}
No unmarked position of $\alpha$ can become marked. Every
entry into $\alpha$ after removing $X$ was already allowed at
cost zero in the old computation. Starting with the update at
$X$, propagate the new costs through the old explicit positions
and their gap maps. Every finite-cost arrival in a gap must
traverse it silently. Otherwise the first stable position would
have been marked in $\alpha$. At a marked cell that loses its
mark use its partial silent map and compose with the two
neighbouring maps, in stack order. These operations produce
exactly the summary of $X\alpha$. The empty suffix gives the
initial summary.

\emph{Bounded simulations.}
Store the state, a pointer to the next position in the summary,
the input position and all cells newly written above the
untouched suffix. At most $TR_{\rm rule}$ new cells need to be
stored in any one simulation. Crossing an unmarked gap uses its
map and consumes no input. This is safe throughout a bounded
simulation, since a stable head reached on an old occurrence
within budget would have been marked. Different copies may
use different input positions and pointers into the same list.

\emph{Common first exposure.}
In a collision test first execute the
checker's pending word and stabilise. Tag the occurrences of this
resulting stack, including the new prefix and the stored indices of
the untouched marked suffix. Never transfer an occurrence tag on
rewriting, even to the same spelling.

Testing equality of final stable tagged heads in the same state is
sufficient. A common first exposure with both words exhausted is
followed by identical forced pops to such a head, even if the
meeting took place in a gap. The permanent bottom guarantees its
existence. Conversely, an earlier first exposure of that stable
tag with a letter still to read would have destroyed the tag.
Thus the test does certify a common first exposure.
For clarity, equality of top \emph{symbols} and states would not
suffice. The tag is the index of the actual occurrence, either
in the explicit prefix after the pending word or in the old list.
Everything below that occurrence is untouched in each run.
This also explains why the unmarked cells inside a gap need
no individual tags.
\end{proof}

Annotate each physical symbol by the summary of the suffix
strictly below it. A pop reveals the next annotation, and a
replacement builds the new annotations from right to left.
In particular an access of unbounded length can be generated
one letter at a time while the retained machine is run on the
physical stack. Only its initial checker head needs the bounded
simulation. At no point is a second unbounded stack stored.

\subsection{Decision time and witness length}\label{sec:cost}

\begin{proof}[Proof of Theorems~\ref{th:main} and~\ref{th:state}]
There are at most
\[
     2^{O((\NT(p,T)+1)(1+\log(g+1)+p\log(p+1)))}
\]
summaries, with $g$ stack symbols. Indeed a gap map has at most
$(p+1)^p$ possible values. Since $\NT(p,T)\le(T+2)^p$,
all lists, pending words, costs and bounded simulation data fit in
$\Exp_2((s+2)^{C2^p})$ bits after increasing $C$. A single
simulated path writes at most $T R_{\rm rule}$ symbols. Canonical
return words and their finite access graphs are at most singly
exponential in a polynomial in $s$, by the return grammar in
\sref{sec:words}. The finite graphs can be constructed by
enumerating each rule, a chosen child and the possible intermediate
exit states. Replace long edge words by chains. Silent pops
and the updates of the annotations are internal operations of
the search.

Enumeration of these data and their local updates gives an explicit
pushdown system of size at most $\Exp_3((s+2)^{C2^p})$, constructible
within the same bound after increasing $C$. Products of a fixed
number of such factors and polynomial powers preserve the estimate.
Unreachable annotations need no validation. The initial annotations are
computed from the bottom and every update preserves correctness. After adding a clearing phase
and binarising pushes, reachability follows by saturating triples
of entry state, symbol and exit state. There are polynomially many
triples and implications in the explicit size.
For completeness, in this reachability computation a triple
$(u,X,v)$ means that starting in search state $u$ the annotated
symbol $X$ can be removed with all its descendants, leaving
state $v$. A pop inserts one triple. A replacement by one or
two symbols uses one or two established triples with matching
intermediate states. Taking the least closed set justifies every
triple by a finite derivation. A fresh start symbol can install
the initial stack and the clearing phase can pop even the
permanent bottom. Thus the start-to-cleared triple decides
existence of a successful branch. Negating the answer decides
equivalence.

For a successful triple choose a derivation tree of minimum size.
A triple cannot occur twice on a branch, since its upper
occurrence could be replaced by the lower one. Binary branching thus
costs at most one further exponential in a polynomial in the
explicit size. Each unbounded access is charged to its letter
generation. A bounded choice adds $O(J+1)$ letters when lifting
a distinction. Only one of the two proposed prefixes is needed
at each collision, so the continuation length is counted once.
The bound is therefore $\Exp_4((s+2)^{C2^p})$ for a shortest
distinction after enlarging $C$. The reduction of \sref{sec:final}
gives the language version. Substituting polynomial $p$ gives the
two unrestricted bounds.
\end{proof}

We will also use this implementation with smaller horizons.
More generally, if $L$ and the parameters needed to compute it
fit in $\Exp_j(\poly(s))$ for $j\ge1$, the same argument gives
time $\Exp_{j+1}(\poly(s))$ and distinguishing length
$\Exp_{j+2}(\poly(s))$. The essential estimate is the direct
bound on the number of annotated symbols. Determinising arbitrary
tests on whole stacks could add an extra exponential.

\section{A scalar test using ambiguity}\label{sec:scalar}

The only property of the interval identities needed in this
section is their value at order one when every letter is
replaced by the number one. We ask how many different
\emph{state sequences} a long comparison must admit.
This gives a sufficient condition for \etime{2} independent
of the transfer theorem.

For the retained machine with state set $Q$, let $qR_Xr$ mean
$\ell(qX,r)<\infty$. Form its \emph{return automaton}, with edge
$q\xrightarrow{X}r$ of cost $\ell(qX,r)$ for every such triple.
Its alphabet consists of stack symbols. Even if many shortest
input words realise an exit, we keep one edge. All states can
serve as starts and ends. By \lema{lem:arrival}, a path between
live vertices in the comparison graph is a shortest path for
its endpoints on that stack factor. Otherwise replacing that
part of an access would contradict minimum arrival at the end.

\subsection{Removing forced meetings}

We first isolate an interval where no path can finish early.
This will also let us combine the scalar test with the common
endpoint result. Put $B=B_1$.

\begin{lemma}[A common level before any finish]\label{lem:clean}
For any positive integer $L$, if $H\ge p(L+M+1)$ there are a
live root $v$ of time $a$ and a later spatial level $d$ such that
every continuation from $v$ reaches $d$ live, at a time in
$(a+L,a+p(L+M+1))$.
\end{lemma}
\begin{proof}
Put $f_j=j(L+M+1)$. Start at a root of time $a$ with
$a+f_j\le H$. Let $b$ be the first level where some descendant
reaches time at least $a+f_j$. Suppose the number of descendant
vertices at any level strictly before $b$ is at most $j$.
Initially take the source and $j=p$.

All paths reach the predecessor level $b-1$ live. A path causing
the crossing has time at least $a+f_j-M>a+L$ there. If all the
times at $b-1$ exceed $a+L$, take this level as $d$. This always
happens for $j=1$.

Otherwise fix a slow path reaching $b-1$ by time $a+L$. On the
crossing path take the first vertex of time $a'>a+L$, which occurs
by $b-1$. We have $a'\le a+L+M$, so $a'+f_{j-1}<a+f_j$.
The new first crossing for this smaller budget is no later than
$b$. Up to but excluding it the slow path supplies a vertex on
every level, outside the new descendants since its time is at
most $a+L$. Thus the width bound falls to $j-1$. Restart there.
The process terminates, and the conclusion refers to the final
root and its own time.
\end{proof}

\begin{lemma}[An alternative endpoint]\label{lem:avoid}
Under the scalar identity, let $u$ be any descendant of $v$ up
to level $d$ of \lema{lem:clean}. If $u$ reaches $w$ by that
level and $\tau(w)-\tau(u)>B$, then $u$ can also reach a
different live vertex on the level of $w$.
\end{lemma}
\begin{proof}
All continuations from $u$ reach that level live. If all pass
through $w$, fix one access $x$ to $u$ and one continuation $y$
from $w$. The scalar evaluation of $P[x,y]$ is the sign of that
continuation times the positive number of words from $u$ to $w$.
Its degree is $\tau(w)-\tau(u)>B$, a contradiction.
\end{proof}

The common level is essential. On an arbitrary spatial interval
a path avoiding $w$ might simply finish earlier and give no
alternative live endpoint.

\subsection{A finite filter on the return automaton}

Start with the set $S=Q$ and any tracked state $q\in S$. On a stack
letter $X$, compute
\[
             S'=S R_X=\{r:\exists u\in S,\ uR_Xr\}.
\]
Discard the step if $|S'|<2$. Otherwise follow any edge $qR_Xr$
to $(S',r)$. Retain only states reachable from the indicated starts.
If $p=1$ there are no surviving steps. An optional refinement
uses the last $l-1$ table edges as memory, initially empty.
Reject a step whenever
a suffix of at most $l$ edges costs more than a shortest path on
that stack word with those endpoints. Here $l\ge1$ is polynomial
in $s$. The choice $l=1$ adds no restriction.

Require that within each strongly connected component of this
automaton, two paths with given endpoints and a given stack word
are always identical. Call this \emph{internal uniqueness}. It is
checked by a synchronised square in the component, with a bit
recording a visit to different states. Start on the diagonal and
test for a return to the diagonal with the bit set. The size of
the filter and this test are at most singly exponential.
The test on a component is the usual exclusion of two different
cycles with the same word at one state, familiar from the study
of ambiguity~\cite{ws}. Indeed, append a common return path to
two different paths with the same endpoints. For the optional
memory, compute the shortest cost on a given factor by updating
the vector of minimum costs, as in \eqref{eq:time}.

\begin{theorem}[Filtered ambiguity]\label{th:scalar}
Under internal uniqueness, a graph satisfying the scalar identity
is impossible at the singly exponential horizon given below.
Consequently the search of \sref{sec:algorithm} decides trace
equivalence in \etime{2} against an arbitrary opponent.
\end{theorem}
\begin{proof}
Let $n\ge1$ be the number of filter states, and put $C=B+M+1$.
Choose $r\ge1$ with $2^r>nN_{rC}$. Set $T=rC$, $L=nT$ and use
\[
             L'=B+M+L,\qquad H=p(L'+M+1)=p(B+2M+L+1).
\]
Apply \lema{lem:clean} with budget $L'$.
We can take $r$ polynomial in $s$, since $\log n,\log(C+2)$ and
$p$ are polynomial and $\log N_{rC}\le p\log(rC+2)$.
From the resulting root $v$ of time $a$, follow any continuation
to its first time strictly above $a+B$, at a vertex $v'$.
Its time is at most $a+B+M$. Every descendant of $v'$ through
the next $L$ letters has time at most $a+L'$. Since every
continuation reaches level $d$ at a time strictly greater than
$a+L'$, all these descendants are strictly before $d$.

Start at $v'$ with $S=Q$ and empty memory. At the level of $v'$
this $S$ contains the states of all descendants of $v$ there.
The updates $S\mapsto S R_X$ preserve this inclusion up to $d$.
At every level visited in the stated budget there is a descendant
of $v$ more than $B$ letters from $v$, hence at least two
reachable states (possibly at different times) by
\lema{lem:avoid}. The filter therefore retains all these paths.
The optional memory is safe by the minimum-arrival property.
At a restart keep the filter state of one fixed access,
including its set $S$ and its memory.

\proofpart{Why a branch is forced.}
From any live vertex of time $a$ with $a+C<H$, follow the sequence
of states while the successor state is unique. Stop on first
exceeding $a+B$. Every step up to this crossing has only live
destinations. If there was no branch into two states, every
continuation passes through the same vertex at the crossing.
Fix the access to the starting vertex and one suffix from the
crossing. At all letters equal to one the interval polynomial is
a nonzero sign times a positive integer, a contradiction. Thus a
branch into two states is available within $C$ letters.

If every lifted continuation from a restart stays in its component
for $T$ letters, iterate this branch choice $r$ times on every
path, using one word per chosen edge. Extend each path through
forced silent edges to a vertex about to emit. This is possible
because the budget ends strictly before $H$. Two of the $2^r$
paths differ in state at the level of their first selected split.
If they end on the same level at the same lifted state, internal
uniqueness fails, since the stack word is the same. Yet there are
at most $nN_T$ such endpoints by Corollary~\ref{lem:count}. Hence some
continuation changes component within $T$ letters. Restart there.
The budget $nT$ would force $n$ strict component changes, which
is impossible. With this choice of $H$, use $L=H$ in \sref{sec:algorithm}.
The scalar identity alone excludes the graph that would result
from a failure of progress. The cost estimate in
\sref{sec:cost} gives the claimed time and a triply exponential
witness bound.
\end{proof}

\subsection{A strict improvement with ties}\label{sec:ties}

Even deleting just those letters $X$ with $|Q R_X|\le1$ gives a
sound sufficient test, polynomial in the table size without memory.
Indeed the filtered automaton projects to the remaining automaton.
For a fixed start, the set component and the optional memory update
deterministically. Two distinct paths between the same states in a
filtered component project to different state sequences inside one
component when the same memory convention is used on both sides.
Thus the criterion includes the corresponding ambiguity test
without the set filter.

For a concrete example take states $u,v,w$, and the following
nonempty rows. Every listed exit costs one except for $W$ as
explained below.
\[
 \begin{array}{c|ccc}
       &u&v&w\\ \hline
 F     &\{v,w\}&\varnothing&\varnothing\\
 G     &\varnothing&\{u\}&\{u\}\\
 W     &\{u,v,w\}&\varnothing&\varnothing
 \end{array}
\]
Different choices at a head use distinct input letters. At $uW$
the machine may insert $F$ or $G$ just under $W$ and may pop
$W$ to $u$. Its exit costs to $u,v,w$ are $1,3,3$. Start at $uW$
above a blocking bottom. On $(FG)^a$ there are $2^a$ shortest
state paths from $u$ to $u$. No local shortest-path check, even
with arbitrarily large fixed memory, removes these alternatives.
For any memory length, fix a sufficiently long common tail of
$FG$ pairs taking the $v$ branch. From the resulting memory state
at $u$, choose either arm of one pair and append that tail again.
This gives two different cycles on the same word at the same
lifted state. Yet $G$ has image $\{u\}$. Deleting it leaves no
ambiguous component, since the only possible cycle is the self
exit at $u$ on $W$. This example also shows why the
number of shortest paths by itself is insufficient to explain
a failure of the scalar test.

\section{When different arrival times can be equalised}\label{sec:refinements}

For the general proof it sufficed to count states at a level.
We now give a different parameter. The intuition is that the
existence of many separated arrival times explains only half of
what must happen. On a suitable stack factor the accumulated
differences must also be exactly cancelled. Here is the precise
condition. Two tracks are in the same group at a boundary if
their paths are in the same state there.

\begin{definition}[A pattern on the return tables]\label{def:pattern}
Fix $1\le m\le p$ and an integer $T\ge1$. Take $k=m+1$ paths,
numbered $0,\ldots,m$, on the same word of stack symbols, with a
common initial state, a common final state and an interior cut.
All states on the paths belong to a single strongly connected
component of the return automaton. Require the following.
\begin{enumerate}
\item On the left of the cut the equality partition of the tracks
starts with one group. In a step it stays unchanged or splits the
first member off the remaining group, in order $0,1,\ldots,m-1$.
At the cut all states are different. On the right groups can merge
and never split again.
\item Let $a_i$ be the cost of path $i$ up to the cut. For
$g_j=a_j-a_{j-1}$, $1\le j\le m$, require
\begin{equation}\label{eq:gaps}
     g_j\ \ge\ T\left(1+\sum_{l>j}g_l\right).
\end{equation}
\item All $k$ total costs are equal. Equivalently, if $b_i$ are
the suffix costs, $b_{j-1}-b_j=g_j$ for every $j$.
\end{enumerate}
Write $\mathcal D_m(T)$ for existence of these paths.
\end{definition}

The term \emph{diamond} below means this family of paths from one
state to one state with a distinguished cut. A stack factor in the
test need not be reachable. We use only one-cell costs, so the test
may accept paths that are globally suboptimal. In the actual graph
we will obtain globally shortest paths on a reachable factor.
The logical implication is from a long graph to a diamond.

There is a stronger test. Write $\widehat{\mathcal D}_m(T)$ for
Definition~\ref{def:pattern} with the following additional requirement.
End the paths at their \emph{first} common state after the cut.
At every position on every selected path with more than $B_1$
letters of cost left to pay, the remaining stack word must also
allow a route from that state to an endpoint different from the
chosen common endpoint. The alternative may leave the component.
We place no restriction on the alternative's cost. The unadorned
pattern uses only the return tables. The stronger pattern also
uses the value of $B_1$ from the original pair.

Define $\mu$ as the least $m$ for which $\mathcal D_m(T)$
fails for some positive integer $T$, and $\widehat\mu$ analogously
for $\widehat{\mathcal D}_m(T)$. These parameters exist since a
cut has at most $p$ distinct states. We have
$1\le\widehat\mu\le\mu\le p$.

\begin{theorem}\label{th:refine}
The parameters $\mu,\widehat\mu$ can be computed in singly
exponential time. In the bounds of \te{th:state} one may replace
the exponent parameter $p$ by $\widehat\mu$, or by $\mu$.
\end{theorem}

\begin{proof}[Proof outline]
The first part of the proof selects successive pairs of arrivals,
always continuing on the later path. This makes the successive
gaps decrease as in \eqref{eq:gaps}. For the second part we
consider the set of vertices from which the next time threshold
is crossed. If the chosen paths cannot meet at such a vertex,
one of the paths loses a definite fraction of the available
targets. Repeating this argument forces a common target, since
\sref{sec:count} bounds the number of targets. The scalar argument
of \sref{sec:scalar} then gives the additional condition for
$\widehat\mu$. Finally we replace the unbounded quantifier over
$T$ by one explicit threshold. The details, including the cost
of the finite test, are in \appref{sec:pattern}.
\end{proof}

\subsection{Many independent forward delays, one way to repay them}

Take $p\ge3$ states $q,d_1,\ldots,d_{p-1}$. A table entry below is
an exit state with its cost in parentheses. A choice of exits
uses distinct input letters. Zero is a forced silent pop. Except
for a generating top described below, all positive edges are
one-letter pops.
\[
\begin{array}{c|cc}
     &q&d_j\\ \hline
 F_i &q(1),d_i(1)&d_j(1)\\
 X   &q(1)&d_j(0)\\
 Y   &q(0)&d_j(1)\\
 P   &q(1)&d_l(1)\quad(1\le l<p)\\
 Z   &q(1)&q(1)\\
 B   &q(1)&\text{no exit}
\end{array}
\]
A top $W$ at $q$ can insert any of these symbols below itself or
pop to $q$. It has no rule at the $d_j$. Start at $qW$ above a
blocking bottom. Thus every indicated table word can occur after
$WB$. The filter $B$ makes the state at its end necessarily $q$.
The table relation of $W$ includes exits via insertions. We use
only that its sole possible source is $q$.

On the prefix
\[
              F_1X^{n_1}F_2X^{n_2}\cdots F_{p-1}X^{n_{p-1}}
\]
the successive minimum gaps in order $d_1,\ldots,d_{p-1},q$
are exactly $n_1,\ldots,n_{p-1}$. They can grow at independently
chosen rates. On $P$ the $d_j$ alone exhibit repeated equal
choices inside a component, surviving every local minimum check
and the set filter of Section~\ref{sec:scalar}.

\shorthead{What the common endpoint adds.}
At a cut with three distinct states, at least two are $d$ states.
Until the next $Z$, both pay exactly the same cost on every
possible step. They may change their indices at $P$ but cannot
leave the set of $d$ states. Neither $W$ nor $B$ can be used
while they remain there. At $Z$ they are forced to merge, and
after a merge the pattern does not allow them to split again.
Thus their strictly different prefix costs can never be equalised.
The same reasoning applies if no $Z$ occurs. This excludes
$\mathcal D_2(1)$. On the other hand $F_1X^nY^nZ$, cut just
before the first $Y$, realises $\mathcal D_1(n)$. Hence $\mu=2$
for every $p$, giving the 3-EXPTIME estimate.

\subsection{Independent repayments restore the full state count}

Add, for each $i$, a symbol $Y_i$ paying one at $d_i$ and zero
at every other state, always preserving the state. Let $W$ also
generate these symbols. For arbitrary positive $n_j$ put
$u_i=\sum_{j=i}^{p-1}n_j$. Use the factor
\[
  \underbrace{F_1X^{n_1}\cdots F_{p-1}X^{n_{p-1}}}_{\text{before the cut}}
  \ \underbrace{Y_1^{u_1}\cdots Y_{p-1}^{u_{p-1}}Z}_{\text{after the cut}} .
\]
Each route that switches at $F_i$ saves $u_i$ letters up to the
cut and pays exactly $u_i$ afterwards. The route remaining at $q$
pays none of these latter charges. There are exactly $p$ routes
from $q$ to $q$ over this factor, all of the same cost, hence
all shortest. Their successive gaps are the $n_i$. Choose them
backwards by \eqref{eq:gaps} with equality. Using just the first
$m$ indices in the same construction realises every $m<p$.
All states are in one component by $F_i$ and $Z$. Thus $\mu=p$,
even with reachability and actual shortestness required.

For example, with $p=4$, $T=2$ and $(n_1,n_2,n_3)=(18,6,2)$,
the costs on the factor are as follows.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
State at cut & $d_1$ & $d_2$ & $d_3$ & $q$\\
\midrule
Prefix &3&21&27&29\\
Suffix including $Z$ &27&9&3&1\\
Total &30&30&30&30\\
\bottomrule
\end{tabular}
\end{center}

\shorthead{The combined test changes the example.}
As stated, the last $Z$ forces a unique state. To make even
$\widehat\mu=p$, give every state on $Z$ an additional one-letter
exit to $d_1$. The old routes to $q$ stay shortest between their
endpoints. Every vertex before the final step can follow the same
route up to $Z$ and use the alternative exit. Thus all the
diamonds above survive the stronger test for arbitrary $T$.

\subsection{Why stopping at the first meeting matters}

There is a strict separation between the two numerical tests.
Keep the individual $Y_i$ and the single exit to $q$ at $Z$,
but delete $P$ (also from the generator). Then $\mu=p$ by the
same displayed factors. With three or more distinct states at
the cut, two different $d$ states can first coincide only at
$Z$. This step sends \emph{every} path to $q$. Hence the first
full meeting must be there, with no possible alternative endpoint
on the same suffix. The earliest track has remaining cost at
least $T_*>B_1$, which contradicts the stronger test.
Consequently $\widehat\mu\le2$. Appending an extra branching
symbol after the meeting would obscure precisely this obstruction.

\section{Concluding remarks}\label{sec:conclude}

The spatial argument bounds the number of applications of the
detection theorem. Each application sets a new length scale via
the interval identity. Enumerating bounded words and stack
annotations adds one exponential to the horizon bound.

\shorthead{Dependence on the external detection theorem.}
Theorem~\ref{th:scalar} uses only the scalar interval identity.
To see what the general proof gives without \cite[Theorem~20]{bm},
replace $F(u)$ in \eqref{eq:update} by $2^{\lceil\log u\rceil}$.
A nonzero homogeneous polynomial computed by a $u$-vertex ABP
has degree $j<u$. Choose a word with nonzero coefficient and
form a directed path of $j$ edges spelling it. Its letter adjacency
matrices recover that coefficient in the first-to-last entry.
Pad from order $j+1$ to the stated order.

With this choice, one update takes $x=\log d$ to at most
$9x+O(\log(S+2)+\log(W+2))$. Iterating $W$ times and then
using the size updates and powers of four in \eqref{eq:D}
gives $\log D(p,p,S)\le 2^{O(p)}\log(S+2)$. The estimate for
$\log S$ in \sref{sec:recurrence} now gives
$q_w\le 2^{q_{w-1}+P(s)}$ for a polynomial $P$ independent of $w$.
Taking $P$ large enough gives $q_w+2P(s)\le 2^{q_{w-1}+2P(s)}$.
Hence the horizon, decision time and distinguishing length are
bounded by $\Exp_{p+2}(\poly(s))$, $\Exp_{p+3}(\poly(s))$ and
$\Exp_{p+4}(\poly(s))$, respectively. These bounds are elementary
for fixed $p$.

\shorthead{A possible improvement.}
A scalar ABP detection estimate
$\log F(u)=O(1+\log\log(u+4))$ in place of the quadratic
estimate in \appref{app:rank} would give a linear recurrence
$Q_i\le \poly(s)Q_{i-1}$ in \sref{sec:recurrence}. Indeed the
same proof then bounds the local log-order by
$O(W(1+\log\log(S+4)+\log(W+2)))$. The grouping argument adds
only a polynomial in $W$. This would give \etime{4} for general
DPDAs. The present proof uses no such improvement.

Can the signs further restrict meetings? In the example with two
exits on $Z$, simultaneous compensation and alternative endpoints
still permit all $p$ stages. The finite tests use only part of the
information in the identities for fixed exterior words.

\section*{Use of AI tools}
\phantomsection
\addcontentsline{toc}{section}{Use of AI tools}
The authors used ChatGPT 6.3 Astra to explore proof strategies,
develop and check arguments and examples, and draft the manuscript.
Claude Opus 5.5 assisted with proof reviews, including the use of
\cite[Theorem~20]{bm}, and computational checks of counting arguments
and examples. OpenAI Codex (GPT-6) assisted with checking estimates
and references, revising the text in response to reviews, and
testing the \LaTeX{} source. These checks do not constitute formal
verification.

\appendix
\clearpage
\section{Proof of the uniform interval identity}\label{app:local}

We prove \te{th:local}. The main issue is that the degree of the
first difference of two series need not be the degree of a
particular interval of that difference. An evaluation of the
whole series can also lose all the information in one particular
pair of exterior words. We will preserve the exterior words
separately, using a division ring for their coefficients. Two
central variables then record the length inside and outside
the chosen interval.

Fix a positive integer $d$ and a tuple of rational $d$-by-$d$
letter matrices $X_a$. A word series is a formal linear
combination of words. Multiplication is defined by concatenation,
summing over the finitely many factorisations of each word.

\subsection{Unambiguous equations for trace series}

Use a matrix $R_U$ and a column $J_U$
of word series for a stack block $U$. The entry $(q,r)$ of $R_U$
counts first exposures of the boundary under $U$ in state $r$,
starting in $q$. The entry $q$ of $J_U$ counts words ending at a
stable configuration strictly above that boundary, without having
exposed it. Multiplication concatenates words. Then
\[
      (R_\eps,J_\eps)=(I,0),\qquad
      R_{UV}=R_U R_V,\qquad J_{UV}=J_U+R_U J_V.
\]
A silent pop gives a unit return to its exit state and zero
internal series. For a stable head $qZ$ include the empty word
in $(J_Z)_q$. For each visible rule $qZ\step{a}r\gamma$ add
$a$ times row $r$ of $(R_\gamma,J_\gamma)$ to the corresponding
row for $Z$. With the permanent bottom symbol in the initial
block, the required trace series is its internal series at the
initial state.

These are unambiguous grammar equations. Each split is forced
by the first exposure of a specified boundary, even for an empty
return word. Use auxiliary variables for blocks to obtain binary
rules, with separate terminal, empty and unary rules allowed.
This needs only polynomial size by using suffixes of the written
blocks. Trim each grammar to reachable productive variables.
A cycle of unary dependencies or binary dependencies through
nullable siblings could be inserted into a successful derivation
without changing the yield, violating unambiguity.

For example, to form $J_{UV}$ one either stops inside $U$ or
first returns from it, in a uniquely determined state, and
then stops inside $V$. If the last letter causes a silent
return through the boundary, only the second choice is
available. This is the reason for requiring stability in the
definition of internal stopping. For the size bound, an
auxiliary variable for a block, entry and exit can use one
split after the first symbol, with a choice of one intermediate
state. Rule letters are factored off as terminal variables.
Only suffixes of explicit replacement words and of the two
initial stacks are required. The potentially long productions
used for the bound \eqref{eq:M} are never enumerated here.

\subsection{Orders in the algebra generated by the entries}
Let $g_0$ count the variables of the two grammars together.
After replacing each $a$ by $tX_a$, the $m=g_0d^2$ scalar entries
$Y_1(t),\ldots,Y_m(t)$ solve polynomial equations
$G(t,Y)=0$ of degree at most two. The Jacobian in $Y$ is
invertible at $t=0$ on this branch. Indeed, the dependencies at
the constant term are among the acyclic ones just described.
Let $V_j$ be the rational span of all monomials of degree at most
$j$ in the $Y_i(t)$, evaluated as power series.

\begin{lemma}[Order estimate]\label{lem:order}
For every nonzero $H\in V_j$, the least exponent with a nonzero
coefficient is at most $(j+1)3^m$. This holds also for the left
span $F V_j$ over a division ring $F$ containing $\Q$ centrally,
with $t$ central.
\end{lemma}
\begin{proof}
Write $H=h(Y(t))=t^e u(t)$, with $u(0)\ne0$ and $e>0$, the case
$e=0$ being immediate. Append $h(Y)=s^e$ to the equations, over
$\mathbb C((s))$. There are at least $e$ distinct simple solutions.
Choose an $e$th root of the unit $u(t)$, invert $t u(t)^{1/e}$
under composition and substitute each $\zeta s$ with $\zeta^e=1$.
The old Jacobian in $Y$ stays invertible. Eliminating its columns
leaves the derivative of $H(t)$, which is nonzero at these points.

Add $\delta Y_i^3$ to old equation $i$ and $\delta t^{j+1}$
to the last equation. Each solution lifts to a distinct solution
over $\mathbb C((s))((\delta))$, by solving at successive powers
of $\delta$ with the original invertible Jacobian. In the quotient
by the perturbed equations, replacing any $Y_i^3$ or $t^{j+1}$
strictly reduces total degree. Thus at most $3^m(j+1)$ monomials
span the quotient. Evaluation onto the $e$ distinct solutions is
surjective by polynomial interpolation, giving the bound.
For coefficients in $F$, apply a rational linear functional to
the finite-dimensional span of the multipliers in the expression
for $H$, choosing it nonzero on the leading coefficient.
\end{proof}

\subsection{Retaining both exterior words}
When $x,y$ are nonempty,
write $x=x'a$ and $y=by'$. Fix only $a,b$ and form the series
of triples $(u,z,w)$ with coefficient $f(uazbw)$. A mark is
a chosen occurrence of its letter. The same letter can appear
elsewhere. Each triple determines both marked positions in the
original word. Omit a mark and its entire exterior track if
the corresponding exterior is empty. Write $c$ for the number
of marks.

We call the middle word $z$ the \emph{focus}. An exterior
track records just one of $u$ and $w$. For example, with
two marks we must preserve the information that the coefficient
of a particular pair $(u,w)$ at a prescribed focus length
is the matrix sum over all middle words of that length.
Keep $z$ in forward order and use the reversed words on the
two exterior tracks. Start with the rational function field in
independent commuting variables $z_{i,a,j}$ for tracks $i=1,2$,
letters $a$ and integers $j$. For track $i$ adjoin a skew
Laurent variable $S_i$ with $S_i b=\sigma_i(b)S_i$, where
$\sigma_i$ advances the last index on that track only. Take the
two skew Laurent series extensions successively, fixing the
other shift. This gives a division ring $F$. Indeed a nonzero
skew Laurent series has a lowest term. After factoring it out
the remaining unit has an inverse by the geometric series.
Encode a letter on track $i$ by
$z_{i,a,0}S_i$. The two tracks commute with each other. Distinct
tuples have linearly independent encodings over $\Q$, since the
monomials record the letter at each position on each track.

Give each exterior letter a further central factor $v$ and
evaluate focus letters by $tX_a$. The marks have weight one.
More precisely, if $\phi_i$ denotes the encoding and
$\overleftarrow{u}$ the reversal of $u$, the matrix series for
two marks is
\[
 \sum_{u,z,w} f(uazbw)\,
 v^{|u|+|w|}t^{|z|}\,
 \phi_1(\overleftarrow{u})\phi_2(\overleftarrow{w}) X_z ,
 \qquad X_{a_1\cdots a_j}=X_{a_1}\cdots X_{a_j}.
\]
The marks fix positions in a derivation and are not multiplied
into the evaluation of $z$. With only a left mark the word is
$uaz$, with only a right mark it is $zbw$, and without marks
it is $z$.

Every entry $A$ of the resulting series belongs to $F[[v,t]]$,
since there are only finitely many tuples of each total length.
All terms below total degree $n-c$ vanish. If
$P_f(x,y)(X)\ne0$, one entry has a nonzero term
\begin{equation}
                         t^\lambda v^{n-c-\lambda}             \label{eq:firstmon}
\end{equation}
on that first layer. Indeed the prescribed exterior tuple alone
has a nonzero coefficient at that entry, and the encoding prevents
cancellation by other tuples.

\subsection{A finite linear system for the marked paths}
Put $K=F((v))$.
For any selected entry we can write
\begin{equation}
       A=a_0 P^{-1}b_0,\qquad
       P=I-T,\qquad T\in(KV_1)^{r\times r} ,                  \label{eq:path}
\end{equation}
where $a_0,b_0$ are constant in $t$, and $r$ is polynomial in
the binary grammar size and $d$. Here $T$ is the adjacency
matrix of a finite path system.
\begin{itemize}
\item For a subtree containing just the left mark, follow the
ancestry of its marked leaf upwards. Use one vertex per possible
grammar variable. Passing a binary rule adds either the reversed
left sibling on the left exterior track, or the right sibling
on the focus track. Both are appended on the right of the
accumulated product, since the exterior is reversed and commutes
with the focus. Each edge thus has an exterior series as label
or one grammar variable on the focus track. A unary rule adds
nothing and the leaf is a terminal rule for the chosen letter.
\item For a subtree containing just the right mark, the left
sibling is in the focus and the right sibling is on the reversed
right track. Both are prepended. Use edges in the opposite
direction, from the root of this subtree towards the marked leaf.
\item For two marks, their lowest common ancestor uses a binary
rule. Connect the two systems by an edge for that split rule,
from its left child variable to its right child variable. Its
label sums the exterior contexts above the split, including
the choice of the start term and its sign. This is one series
on \emph{both} exterior tracks. It preserves any dependence
between the two sides. In the product the reversed left part
below the split precedes the reversed left context above it.
On the right the order is reversed, exactly as required.
\end{itemize}
A context coefficient is finite, since we could fill the hole
by a fixed productive derivation and use unambiguity. With one
mark take just the corresponding system at the start variable.
With no mark use an edge labelled by the whole start series.
The decomposition by marked leaves is unique, including when
siblings are nullable. Expand focus matrices by their $d$ indices,
using scalar exterior labels times the identity. Add a source
and sink for the desired entry, taking separate copies for the
two start terms if needed. The entries of $T$ at $t=v=0$
describe an acyclic graph by the nullable-sibling argument and
the one-way connection at the split. Hence $P$ is invertible
over $K[[t]]$. For an effective uniform $r$ take the maximum size
of these graphs over the finitely many choices of marks, keeping
even zero edges. For example, with disjoint grammar variables
and a common source and sink, $r=d(2g_0+2)$ suffices. No exterior
series has to be computed.

To see the order of multiplication at the joining edge explicitly,
write the two exteriors below the split as $u_1,w_1$ and the
two outside it as $u_0,w_0$. The full exteriors are $u_0u_1$
and $w_1w_0$. The first path, the joining edge and the second
path contribute the track factors in the order
\[
  \phi_1(\overleftarrow{u_1})\,
  \big(\phi_1(\overleftarrow{u_0})
         \phi_2(\overleftarrow{w_0})\big)\,
  \phi_2(\overleftarrow{w_1}).
\]
This is the desired product. The coefficients belonging to
the context above the split must be summed jointly, since its
two exteriors need not occur independently.

\subsection{Elimination without commuting the exterior coefficients}
Put $H_j=\dim_\Q V_j$. We first establish
\begin{equation}
                 (j+1)(H_{j+1}-H_j)\le m H_j .                 \label{eq:hilbert}
\end{equation}
Consider monomials in graded lexicographic order and retain each
one whose evaluated series is independent of its predecessors.
The retained exponent vectors form a down-set, since dependence
on earlier monomials persists upon multiplication. Let $s_i$
count those of exact degree $i$. For a retained vector of degree
$i+1$ charge each immediate predecessor with multiplicity equal
to the coordinate decreased. Each predecessor receives at most
$i+m$, so $(i+1)s_{i+1}\le(i+m)s_i$. Summing from zero through
$j$ gives \eqref{eq:hilbert}. The same basis works over $K$,
since independence of a finite list is witnessed by finitely
many rational coefficient positions.

Set $h=rm$ and solve the left-linear system
\[
                       \eta P=Q a_0
\]
for a row $\eta$ and a scalar $Q$ with entries in $KV_h$.
There are $(r+1)H_h$ scalar unknowns over $K$ and at most
$rH_{h+1}$ equations. The former number is strictly larger by
\eqref{eq:hilbert}. In a nonzero solution $Q\ne0$, since $P$
is invertible. It follows from \eqref{eq:path} that
\[
                       QA=J,\qquad J=\eta b_0\in KV_{h+1}.
\]
Multiply $Q,J$ by a common power of $v$ to remove all negative
powers from their finitely many multipliers in $K$.

Suppose now that \eqref{eq:firstmon} occurs. The first nonzero
total homogeneous parts of $Q,A$ multiply to that of $J$, since
polynomials in central variables over $F$ have no zero divisors.
Their maximum degrees in $t$ add. Thus some term $t^e v^i$
on the first total layer of $J$ has $e\ge\lambda$. For this $i$,
the exponent $e$ is the \emph{least} exponent of $t$ in $[v^i]J$,
which belongs to $FV_{h+1}$. By \lema{lem:order},
\[
                   \lambda\le e\le (rm+2)3^m=:B_d .
\]
This proves \te{th:local}. The estimate is independent of the
two exterior lengths because only the adjacent letters were
fixed in the finite linear system. \hfill$\square$

\clearpage
\section{Detection with a bound on transmitted rank}\label{app:rank}

Here we prove \te{th:detect}. In an ordinary product one can
stop at a cut and regard its state as the output of the prefix
or the input of the suffix. The proof will make several such
cuts at once and retain some of the new inputs and outputs.
We therefore work with a class closed under these operations.
The length of a product is unrestricted. A proof that tested
a concatenation by multiplying the detecting orders of its
two parts would not suffice.

\subsection{Ranks and square witnesses}

Recall $\rho_d$ and $\rho_\infty$ from \sref{sec:slab}.
Say that $d$ suffices up to $k$ when
$\min(k,\rho_d)=\min(k,\rho_\infty)$. Block diagonal evaluation
gives $\rho_d\le\rho_{md}$ for each positive integer $m$.
To detect a scalar nonzero polynomial at some order, take a path
labelled by a word with nonzero coefficient. For each letter use
the adjacency matrix of the edges with that letter. The entry between the endpoints gives the desired
coefficient. The next lemma implies that a nonzero scalar evaluation
at some order gives normalised maximum rank one there.

\begin{lemma}[Generic ranks]\label{lem:generic}
Each $\rho_d$ is an integer. A finite list of polynomial matrices
attains its maxima simultaneously. If $\rho_d(G)\ge k$, there
is a $k$ by $k$ submatrix of $G$ whose normalised maximum rank
is $k$ at that order.
\end{lemma}
\begin{proof}
Maxima are ranks under generic matrices whose entries are independent
commuting variables. Any finite list of nonzero minors can be kept
nonzero by one rational specialisation, since $\Q$ is infinite.

Here is a division ring realisation of these generic ranks.
For each letter $a$ and each $0\le i<d$, take independent variables
$z_{ai0},\ldots,z_{ai,d-1}$. On their rational function field $K$,
let $\sigma$ cyclically advance the last indices. Use skew Laurent
series in $t$, with $tc=\sigma(c)t$. Inverses exist by factoring out a leading term and using the
geometric series for the remaining unit. This gives a division ring. As a right vector space over the commutative
subfield $K((t^d))$ it has basis $1,t,\ldots,t^{d-1}$.

Represent $a$ by left multiplication by $\sum_{i=0}^{d-1}z_{ai0}t^i$.
In column $j$, the $i$th term gives row $i+j\bmod d$, entry
$\sigma^{-(i+j)}(z_{ai0})$ times $t^d$ in case of a wrap and
times one otherwise. These entries are algebraically independent
over $\Q$ since they are distinct independent variables multiplied
by fixed powers of a separate indeterminate. The matrices thus
give the generic ranks. Elimination over the division ring gives
a rank $r$ and an invertible submatrix of each size up to $r$.
On expansion to blocks, a rank $r$ matrix becomes one of rank
$rd$ over $K((t^d))$. This proves both remaining assertions.
\end{proof}
In particular $\rho_\infty$ is a maximum, by integrality and the
bound from the matrix dimensions. This lets us take a witnessing
submatrix at some order even when we are testing a claim about
$\rho_\infty$.

\subsection{The external scalar bound and the local rank test}

We use the following theorem of Balasubramanian and Majumdar
\cite[Theorem~20]{bm}. A nonzero noncommutative polynomial over
a field of characteristic zero, computed by an ABP on at most
$u$ vertices with affine linear labels, has a nonzero matrix
evaluation of order at most $2^{O((1+\log\log(u+2))^2)}$.
The alphabet is any finite set. For a scalar polynomial a
smaller nonzero evaluation can always be extended by a direct
sum to any larger order. We will apply this only to homogeneous
scalar polynomials over $\Q$.

Here are effective choices, so that the construction of the
horizon does not require knowing an unspecified constant.
In \cite[Section~7.6, equation~(16)]{bm} take budget $u^4$.
An ABP on $u$ vertices has degree less than $u$ and for any
homogeneous component its coefficient matrix at a split of the
word has rank at most $u$. Indeed, collect the constant edges
before each letter and at the end. With $C$ the matrix of
constant edges and $A_a$ that of the coefficients of $a$, the
letter matrices $(I-C)^{-1}A_a$ and final column
$(I-C)^{-1}e_{\rm sink}$ give a representation on $u$ states.
The coefficient matrix factors through the state after the
prescribed prefix length. Thus the product of the width and
the cube of one plus the degree is bounded by the chosen budget.
For $u\ge2$ take
\[
 L=\lceil\log(u^4)\rceil,\quad P=2^{\lceil\log(1+3L)\rceil},
 \quad j=\min\{h\ge0:2^{2^h}\ge u\},\quad F(u)=P^{j+1}.
\]
The characteristic-two part suffices for rational polynomials.
Clear denominators and divide by the coefficient gcd before reducing
modulo two. The prefix ranks cannot increase under this operation,
and a nonzero generic entry modulo two was nonzero in characteristic
zero. This uses the rank formulation in (16), so no reduction of a
particular rational ABP modulo two is required. The order $F(u)$
is nondecreasing and a power of two.

\begin{lemma}[Testing the rank of one matrix]\label{lem:localrank}
Let $W\ge1$ and suppose every entry of a matrix has an ABP of
size at most $S\ge2$. Start at $d=1$ and make $W$ updates
\begin{equation}\label{eq:update}
       u=((S+2)(W+2)(d+2))^8,\qquad d\gets dF(u).
\end{equation}
The resulting $\DL(W,S)$ suffices up to $W$.
\end{lemma}
\begin{proof}
After update $k$ we claim sufficiency up to $k$. It suffices
to treat a matrix attaining rank $k$ at some order, since earlier
targets persist on multiples. Restrict it to a $k$-by-$k$
square witness from \lema{lem:generic}. The induction hypothesis
applies also to this smaller matrix, and provides a corner
attaining $k-1$ at the old order. Permute coordinates if necessary.

Call the square witness $T$ and the corner $T_{11}$. For $k=1$ use the empty corner. Choose a rational
point $X$ for the corner. Substitute $X_a+Z_a$ for each letter, using
a separate free letter for each entry of each $Z_a$. The Schur
complement
\[
                   C=T_{22}-T_{21}T_{11}^{-1}T_{12}
\]
has a nonzero formal entry at this point. Indeed at an order $de$
that is a multiple of a witness order and of $d$, the full matrix
and the corner can be made invertible simultaneously. The block
substitution covers every tuple there. On the line from
$X\otimes I_e$ to the joint witness the rational inverse of the
corner is defined at both ends. An identically zero series would
vanish along the line and contradict the witness.

For the degree bound write $T=A P^{-1}B$ using the disjoint union
of the entry ABPs, where $P=I-N$ and $N$ is strictly upper
triangular. After substitution the Schur complement has representation
\[
 C=[A_2\ \ 0]
 \begin{pmatrix}P&B_1\\ A_1&0\end{pmatrix}^{-1}
 \binom{B_2}{0}.
\]
The pencil is invertible at zero and has dimension
$r\le d(k^2 S+k)$. Normalise the constant term to the identity.
The spaces spanned by reachable rows of lengths at most $i$
stabilise by $r-1$, since equality once implies equality forever.
Hence a nonzero entry has a nonzero component of degree at most
$r-1$. Unrolling it needs at most $r(r+1)+2\le u$ vertices.

Apply the scalar theorem to that component. A common rational
scaling of the new matrices keeps the corner invertible and the
Schur complement nonzero, since only finitely many parameter
values have to be avoided. The ordinary rank at $d'=dF(u)$
exceeds $(k-1)d'$. Integrality at a maximum supplies target $k$.
The conclusion concerns a maximum. A particular substitution need
not give a full additional block.

\end{proof}

\begin{lemma}[Cost of the local test]\label{lem:improve}
For $q=1+\log\log(S+4)$ the updates in \eqref{eq:update} give
\[
                 \log\DL(W,S)=O\big(W(q+\log(W+2))^2\big).
\]
\end{lemma}
\begin{proof}
Write $x_i=\log d$ after $i$ updates and $u_0=q+\log(W+2)$.
Taking logarithms of \eqref{eq:update} and using the scalar
bound gives, for an absolute $c$,
\[
       x_{i+1}-x_i\le c\big(u_0+\log(x_i+2)\big)^2.
\]
Inductively $x_i\le C i u_0^2$ for $0\le i\le W$. Indeed under this
hypothesis $\log(x_i+2)\le\log(C+2)+\log(W+2)+2\log u_0$.
Choose $C$ so large that $c(4+\log(C+2))^2\le C$. This proves
the induction beginning with $x_0=0$.
\end{proof}

\subsection{The general statement and its proof strategy}\label{sec:ports}

A program has $m$ steps and integer boundary times
$0=c_0<c_1<\cdots<c_m$. At step $i$ concatenate the current
state row and a row of fresh inputs. Multiply on the right by
a polynomial matrix, obtaining a new state row and a row of
outputs. There are no state coordinates at the two outer ends.
Outputs never feed later steps. A coordinate of the state at
boundary $i$ has time $c_i$. A fresh input at step $i$ has time
in $[c_{i-1},c_i)$, and an output has time in $(c_{i-1},c_i]$.
Each entry has degree equal to destination time minus origin
time and is homogeneous. Nonpositive differences require a
zero entry. All computations use row states, so products have
the same order as the letters.

Write $T_i$ for the part of the step from the old to the new
state. Write $G$ for the matrix from all external inputs to all
external outputs. We call external coordinates \emph{ports}.
We assume that the state dimensions and the ABP sizes of
individual step entries are at most $S$. We impose no bound on
the number of ports. A pure product has inputs only at the first
step and outputs only at the last.

\begin{theorem}[Rank test for programs with ports]\label{th:ports}
Let $0\le w\le W$, $W\ge1$ and $S\ge2$. If
$\rho_\infty(T_i)\le w$ for all $i$, then a common order
$D(w,W,S)$ suffices for $G$ up to $W$. We can use
$h=4W+4$, $S^+=((S+2)(h+2))^{20}$ and
\begin{align}
  D(0,W,S)&=\DL(W,S^+),\nonumber\\
  D(w,W,S)&=4^{W(W+1)+2W^2}D(w-1,W,S^+),\qquad w>0. \label{eq:D}
\end{align}
\end{theorem}

The induction is on $w$. When the desired rank is missed, a
short succession of doublings produces equal normalised ranks
at three orders. At a cut, states reached from a left kernel
are then orthogonal to states obtained from a right kernel.
This allows us to disconnect an entire subspace at the cut.
After grouping a bounded number of steps the new program
has smaller transmission rank. Two further inductions deal
with the case in which a cut does not expose a subspace to
disconnect. We give their precise order below.

\subsection{Kernels at a cut}\label{sec:loss}
At an internal cut $i$, call inputs and outputs through step
$i$ early and the others late. Put the early coordinates
first and write
\[
 G=\begin{pmatrix}A&BC\\0&E\end{pmatrix},\qquad
 U_i(e)=\rho_e([A\ B])+\rho_e(E),\quad
 V_i(e)=\rho_e(A)+\rho_e\binom{C}{E}.
\]
Here $G$ is the external transfer and $B,C$ lead into and out of the
cut. Each sum bounds the normalised rank of $G$. At a joint maximum
the maps
\[
   \lambda\longmapsto\lambda_1B(X)
       \quad(\lambda G(X)=0),\qquad
   z\longmapsto C(X)z_2\quad(G(X)z=0)
\]
have image dimensions $e(U_i(e)-\rho_e(G))$ and
$e(V_i(e)-\rho_e(G))$. For example, the first kernel is described
by $\lambda_1[A(X)\ B(X)]=0$ and $\lambda_2 E(X)=0$.
Subtract its dimension from that of the left kernel of $G(X)$.

More explicitly the first map sends a row in the left kernel
to the state at the cut produced by its early coordinates. The
second sends a column in the right kernel to the column of tests
on the state at the cut given by its late coordinates. All
ranks in either formula may be taken at one and the same tuple
by \lema{lem:generic}.

\shorthead{Orthogonality under doubling.}
Let $L_i(e)$ and $R_i(e)$ be the rational spans of the slices of
the two displayed states over \emph{all} maximising rational tuples
for $G$. A slice takes the same coordinate in every block of length
$e$. If $\rho_e(G)=\rho_{2e}(G)$ then $L_i(e)\perp R_i(e)$.
Indeed take any two maximising tuples $X,Y$, a rational
$e$-by-$e$ matrix $J$ and a scalar indeterminate $\xi$.
Use the substitution
\[
                 Z_a=\begin{pmatrix}
                   \xi X_a&\xi X_a J\\0&Y_a
                 \end{pmatrix}.
\]
Take $\lambda G(X)=0$ and $G(Y)z=0$. Scale each part of
$\lambda$ at input time $t$ by $\xi^t$.
For nonzero $\xi$ both diagonal blocks retain full generic rank
by row and column scaling. The rank equality forces the pairing of
the upper off-diagonal block with the two kernels to vanish.
To see the last assertion, reorder the evaluated blocks by
copy. For a block triangular matrix with diagonal blocks $P,R$
the excess rank over $\rk P+\rk R$ is the rank of the map
from the right kernel of $R$ to the cokernel of $P$ induced by
the top right block. Here the two diagonal ranks already add
to the maximum possible rank. Hence the pairing vanishes for
all nonzero rational $\xi$ and identically as a polynomial.
A switch on the letter ending at time $s$ contributes to degree
$s$ in $\xi$. At $s=c_i$ an output ending there makes zero
contribution by $\lambda G(X)=0$ followed by $J$. An input there
cannot yet have switched. The remaining coefficient is
\[
                   \lambda_1B(X)(I\otimes J)C(Y)z_2 .
\]
Taking matrix units for $J$ gives orthogonality. This coefficient
uses one common \emph{time} at the state cut.

For example, the coefficient extraction works for a path from
an input at time $t$ to a later output at time $t'$. The
upper off-diagonal entry in its product is a sum over the
position where the evaluation switches from the first tuple
to the second. After the input scaling the exponents are
$t+1,\ldots,t'$. At $c_i$ each path that crosses the cut has
read its entire prefix up to that cut, so that the matrix $J$
acts on the state at that boundary. This explains why one
cannot run the same proof at an arbitrary stack level.

\subsection{Adding ports and disconnecting subspaces}

Assume $\rho_d(G)=\rho_{2d}(G)=\rho_{4d}(G)=r<k\le W$.
At every cut choose type L when $U_i(2d)>r$ or type R
when $V_i(d)>r$, breaking ties arbitrarily.
For now suppose at least one choice is available.
\begin{enumerate}
\item Add input rows spanning $L_i(2d)$ at every L cut. At a joint
maximum of $G$ and the enlarged $G_1$ at order $2d$ the new rows
annihilate the old right kernel by orthogonality. Thus
$\rho_{2d}(G_1)=r$, and $\rho_d(G_1)=r$ by containment and
monotonicity on multiples.
\item Compute $R_i^{G_1}(d)$ afresh and add its basis as outputs at
each R cut, obtaining $G_2$. Orthogonality for $G_1$ at
$d,2d$ shows at a joint maximum that the new output columns
are annihilated by its left kernel, so $\rho_d(G_2)=r$.
At any joint maximum for $G,G_1$ at order $d$, the right kernels
coincide by containment and equality of dimensions. The map $C$
from a given state to old outputs has not changed.
\item At L pass the quotient by $L_i(2d)$, with a fixed rational
section. At R pass the projection of the row state to the
annihilator of $R_i^{G_1}(d)$, and read the new outputs before
projection. Keep all added ports. Call the result $G_3$.
\end{enumerate}

An added input at cut $i$ is injected into the state used by
step $i+1$ at time $c_i$. An added output reads the state
produced by step $i$ at time $c_i$. These operations are folded
into the neighbouring step matrices. In particular no new step
of degree zero is inserted. For a rational basis vector the
injection or observation acts on all coordinates of the
evaluated block, which is why the orthogonality of \emph{all}
slices is needed.

At any fixed substitution the third operation preserves ordinary
rank. At L one can add the removed state components to the new
inputs by a triangular change of input coordinates. At R the
removed contributions to future outputs can be restored from
the new outputs by a triangular change of output coordinates.
To check adjacent cuts, perform the disconnections one at a time.
An earlier disconnection merely changes the map producing the
incoming state. A later one merely changes the map consuming the
outgoing state. The local duplicate input or output remains
available for the corresponding change of coordinates. Therefore
$\rho_d(G_3)=r$ and $\rho_\infty(G_3)\ge\rho_\infty(G)$.

For instance, on an L cut write the old state as $s=s_0+s_L$
in a fixed complement and the removed subspace. Before disconnection
the next step receives $s_0+s_L+x_L$ with a fresh input $x_L$.
After disconnection replacing $x_L$ by $x_L+s_L$ gives the same
state. This is invertible since $s_L$ depends only on earlier
inputs. On an R cut choose a complement to the annihilator.
The new outputs determine the component in this complement, so
its effect on all later outputs can be added back by the analogous
triangular operation.

\subsection{Losing a unit of transmission rank}

Mark steps with external ports \emph{before} either addition.
Consider a cut between two unmarked steps.

\shorthead{L cut.}
Fix the quotient map $\pi$ using the entire rational space $L_i(2d)$.
Only then choose an order-$2d$ simultaneous maximum for $G$, the
terms in $U_i$, $T_i$, and its projection $T_i\pi$. Some nonzero
$\lambda_1 B(X)$ comes from the old left kernel by the dimension
formula. It is in the row space of $T_i(X)$ because step $i$ had
no fresh inputs. Every slice is in $\ker\pi$, so the entire row
is killed by $\pi\otimes I_{2d}$. In particular
\[
                     \rho_{2d}(T_i\pi)<\rho_{2d}(T_i).
\]

\shorthead{R cut.}
Let the rows of $Q$ be a basis of the annihilator of
$R_i^{G_1}(d)$. At order $d$ take a joint maximum including $G,G_1$,
the terms in $V_i$, $T_{i+1}$ and $QT_{i+1}$. A nonzero $C(X)z_2$
from an old right kernel lies in the column space of $T_{i+1}(X)$,
since step $i+1$ had no outputs. It is killed by $Q\otimes I_d$
because the right kernel of $G_1$ is the same at this maximum.
Consequently $\rho_d(QT_{i+1})<\rho_d(T_{i+1})$.

\shorthead{From one order to all orders.}
The strict ordinary loss gives a whole normalised unit by
integrality. At this point the rank bound $w-1$ is known at only
one order. Require $d$ to be a multiple of the local order for the
projected entries up to target $W$. If the rank at infinity were at
least $w$, the local test would already attain $w$ at that order,
a contradiction. The projection at the other end can only lower
rank. No new port belongs to the state-to-state matrix.

The use of the whole space is essential. Consider the three-step
pure product
\[
          [x]\, [a\ b]\, \binom{0}{0}
\]
with unit time increments and distinct letters $x,a,b$. The
middle matrix is a state-to-state transfer of normalised rank one.
The full product vanishes, so every scalar evaluation maximises
its rank and the left kernel is unrestricted. At the second cut
the choices $(x,a,b)=(1,1,0),(1,0,1)$ give both coordinate rows.
Quotienting by just one rational direction leaves a nonzero
linear form of normalised rank one. Quotienting by their span
removes the entire transmitted row space.

\subsection{Grouping steps and completing the induction}\label{sec:close}

We prove \te{th:ports} with the orders in \eqref{eq:D}.
All orders are powers of two. At positive $w$ the starting order
$b_0=D(w-1,W,S^+)$ is a multiple of $\DL(W,S^+)$ by monotonicity of
the explicit formulas.

\shorthead{What a group costs.}
One changed entry needs at most $(S+1)^2$ old entry programs,
with constant edges for the coordinate maps. New ports are
combinations of state coordinates. For a specified starting and
ending port, grouping at most $h$ steps needs at most $h(S+1)^2$
changed entries, joined at their state coordinates. There is no
sum over external coordinates. Thus $S^+$ suffices, even if a
subproblem has arbitrarily many ports. The state-to-state
transfer of a group is the product of those of its steps.
Grouped steps use the outside state times of their groups.
An old input or output keeps its time, and every surviving
path still has degree equal to the difference of its endpoint
times. For a size check one may use disjoint copies of the old
ABPs. A coordinate change uses at most $(S+1)^2$ copies of
size $S$ per entry and two new endpoints. A group uses at most
$h(S+1)^2$ such entries and at most $(h+1)(S+2)$ connecting
vertices for a fixed entry. This is less than $S^+$.

\shorthead{The consequence of a plateau.}
Assume the result at smaller $w$ for all sizes. Suppose at most
$2W$ steps are marked. Fix an attainable target $1\le k\le W$
and a multiple $b$ of $b_0$ such that at every internal cut
$U_i(b)\ge k$ or $V_i(b)\ge k$. We claim that $4^k b$ attains $k$.

Suppose otherwise. The $k+1$ normalised ranks at the orders
$b,4b,\ldots,4^k b$ form a nondecreasing sequence of integers in
$\{0,\ldots,k-1\}$. Two successive values must therefore agree.
Write $d,4d$ for their orders. Since $d$ divides $2d$ and $2d$
divides $4d$, we have
\[
          \rho_d(G)=\rho_{2d}(G)=\rho_{4d}(G)=r<k.
\]
At a cut with $U_i(b)\ge k$, both summands are nondecreasing
on multiples, so $U_i(2d)\ge k>r$. At every remaining cut
$V_i(d)\ge k>r$ for the same reason. We may thus construct $G_3$.
The order $d$ is a multiple of $\DL(W,S^+)$, as required for
the local test on projected entries.

Call a step of $G_3$ low if its transmission rank at infinity is
at most $w-1$. The preceding rank loss at an L or R cut shows
that two consecutive unmarked steps cannot both be non-low.
In any run of non-low steps with $a$ marked steps, there are at
most $a+1$ unmarked steps, at most one in each gap including
the ends.

If a low step occurs, group each low step with the preceding
run of non-low steps. Attach any trailing run to the last group.
Only the last group can involve two runs. If these have $a_1,a_2$
marked steps, then $a_1+a_2\le2W$ since the marks were fixed
before adding ports. Including the low step, the length is at most
\[
       (2a_1+1)+1+(2a_2+1)\le4W+3<h.
\]
All other groups have length at most $4W+2$. Each group transmits
rank at most $w-1$ because its state transfer is a product with
a low factor. The smaller-rank induction at size $S^+$ therefore
attains $k$ at $b_0$ and hence at $d$.

If there is no low step, the entire program is one run of length
at most $4W+1$. Group it into a single step and apply
\lema{lem:localrank} at size $S^+$. Again $d$ is a multiple of
the sufficient order. In either case we used
$\rho_\infty(G_3)\ge\rho_\infty(G)\ge k$, and the conclusion
contradicts $\rho_d(G_3)=r<k$. This proves the claim.

\shorthead{Base case.}
At $w=0$ retain a square witness for $k\le W$. Every unmarked step
has zero state transmission and splits the external matrix into a
direct sum. Each surviving run has at most $2W$ steps. Apply the
local test to the resulting matrices and add their ranks at a
joint maximum. Restriction to a witness at the start of this
argument is what bounds the number of marked steps.

To justify adding the ranks in the base case, a zero
transmission separates earlier input--output pairs from later
ones. A joint maximum at a common multiple of the witnessing
orders attains the sum of the maximal normalised ranks. At the
test order, attaining each summand up to $W$ suffices for their
sum up to $W$.

\shorthead{Pure products.}
Assume first that inputs occur only at the first step and outputs
only at the last. Any interval can use the two boundary states as
external ports. Descend over targets $k=W,\ldots,1$, taking $b$ to
include $b_0$ and all earlier factors. If $D'=4^{2k}b$ misses an
attainable $k$, choose a shortest failing product. Its length
exceeds two by the local test. Each proper nonempty interval
attains at least $k$ at $D'$ by minimality and the product
inequality. Indeed, the rank of the full product at a witnessing
order cannot exceed that of the interval. Turning its boundary
states into ports preserves the size bound and can only decrease
the state-to-state ranks of the new endpoint steps.

For a nonempty interval $Z$ missing both endpoints write the product
as $PZQ$. If $\rho_\infty(Z)=k$, at an order-$D'$ joint maximum the
row spaces of $PZ$ and $Z$ coincide. Multiplication by $Q$ would give
the same rank as $ZQ$, a contradiction. So $Z$ attains at least
$k+1$. For $k=W$ this is impossible since a strictly internal
factor has rank at most $w$. Otherwise the larger target is already
attained at $b$ by descending induction.

At every cut of a proper prefix the right factor is such an interior
interval. Thus $V_i(b)\ge k$ for these prefixes and the plateau
argument gives target $k$ for every proper prefix at $4^k b$.
The whole product now has $U_i(4^k b)\ge k$ at every cut.
Repeating the argument gives $k$ at $D'$, a contradiction.
The cost over the targets is $4^{W(W+1)}$.

\shorthead{Arbitrary ports.}
Again restrict to a witnessing square. Remove empty outer steps
and put the outer state spaces equal to zero. An invertible witness
cannot have an output before the first input or an input after
the last output. Count input steps plus output steps, counting a
step of both kinds twice. This count lies between two and $2W$.
Induct on it for all targets at once. The case two is pure.

With at least two input steps, let $j$ be the last one. At $i<j$
use the two summands in $U_i$. Each loses an input step. For
$[A\ B]$ making the cut an output costs at most the last output
step lost. At $i\ge j$ use $V_i$. The term $A$ loses the last output
step, while $\binom{C}{E}$ has only the cut for input. Thus all
nonzero terms have smaller count. With just one input step and
several output steps transpose, reverse words and steps and
reflect times. Transposing the letter substitutions preserves
the ranks in this reversal.

The chosen sum bounds the target at infinity and attains at least
that target at the previous order by the induction, even when each
summand is capped at $W$. Apply the plateau argument at a cost of
at most $4^W$ per count. This proves \eqref{eq:D}.

In the last induction the count of marked steps used for
grouping always refers to the program \emph{before} adding
ports. To make the quantifiers explicit, for count at most $a$
use a common order for all targets, starting with the pure
order at $a=2$ and multiplying by $4^W$ at each increase.
For the smaller-count matrices used in the cut inequalities,
a boundary state exposed as an external coordinate takes its
boundary time. The state-to-state ranks of the retained steps
cannot increase. A cut with zero inputs or outputs on one
side contributes a zero summand wherever appropriate. This
finishes the proof of \te{th:ports}. \hfill$\square$

\begin{corollary}\label{cor:D}
For $0\le w\le W$,
\[
           \log D(w,W,S)=O\big(W(W+1+\log\log(S+4))^2\big).
\]
\end{corollary}
\begin{proof}
There are at most $W+1$ size updates $S\mapsto S^+$. Writing
$z=\log(S+4)$, one update costs at most
$z'\le 22(z+\log(4W+6)+1)$. After these updates the second logarithm
has increased by at most $O(W+\log\log(W+4))$. Apply
\lema{lem:improve} and add $O(W^3)$ for the powers of four.
\end{proof}
Finally a scalar product in \te{th:detect} is a pure program
with the successive times given by cumulative degrees. The
external input and output are one-dimensional. Its nonzero
polynomial has normalised rank one at some order by the path
evaluation and \lema{lem:generic}. Taking $w=W$ in
\te{th:ports} and using Corollary~\ref{cor:D} proves
\te{th:detect}. \hfill$\square$

\clearpage
\section{Selecting and testing paths with a common endpoint}\label{sec:pattern}

This appendix proves \te{th:refine}. We first force the pattern
of Definition~\ref{def:pattern} inside an actual comparison graph.
We then show how to test the necessary condition in a finite
graph made solely from the machine parameters. This distinction
is important. Repeating a closed walk in the finite graph need
not preserve reachability of a stack, let alone its signed
polynomial.

\subsection{The first crossing of a time threshold}

For a live root of time $a$, the \emph{first crossing} of $a+h$
is the first level where some descendant has time at least $a+h$.
We count all descendant vertices on the levels strictly before it.
If $a+h\le H$, the crossing exists and all counted vertices are live.
For $K\ge1$ take $R,S$ from \eqref{eq:slab} and put
\begin{equation}\label{eq:firstcross}
 d=D(p,p,S),\qquad \lambda=R(\lfloor B_d/R\rfloor+1),
 \qquad F(K)=\lambda+K+M+1 .
\end{equation}

\begin{lemma}\label{lem:firstcross}
If $a+F(K)\le H$ and the local identity holds at the order in
\eqref{eq:firstcross}, two counted vertices on the same level have time
difference at least $K$.
Here the crossing is that of $a+F(K)$.
\end{lemma}
\begin{proof}
Indeed, if no such pair exists, the predecessor of the crossing has
maximum at least $a+F(K)-M$ and minimum greater than
$a+F(K)-M-K>a+\lambda$. All continuations cross the time interval
of length $\lambda$ by then. For a piece $[t,t+R]$ inside it,
the first level with maximum at least $t+K$ is strictly inside
the piece in time, by the gap assumption and the increment bound.
Factoring there bounds the evaluated transfer rank by $pe$ for
matrix order $e$. The size argument of \lema{lem:slab}
bounds each entry's branching program by $S$. Fix an access word
to the root and a suffix after $a+\lambda$ on one complete path.
The resulting nonzero polynomial would be detected at $d$,
contradicting $\lambda>B_d$. The first crossing limits where the
estimates are taken. It does not truncate the signed continuations.
\end{proof}
\subsection{Splitting repeatedly on the later path}

For a fixed $T$, define the stages by
\begin{equation}\label{eq:stages}
 h_0=1,\qquad K_i=(T+2)h_{i-1}+M,\qquad h_i=F(K_i).
\end{equation}
Use the orders of \eqref{eq:firstcross} for $K_1,\ldots,K_m$ with their
own thresholds. The reason for always continuing on the later
path is to make the new large gap appear first in time order.
\begin{lemma}[Ordered gaps]\label{lem:gaps}
Whenever $a+h_i\le H$, from any root of time $a$ one can reach
$i+1$ vertices on a common counted level before the first crossing
of $a+h_i$. Their access paths have the left partition of
Definition~\ref{def:pattern}, and their times in increasing order
satisfy \eqref{eq:gaps} with $i$ gaps.
\end{lemma}
\begin{proof}
For $i=0$ take the root. Otherwise put $h=h_{i-1}$, and choose
two paths to the separated vertices supplied by \eqref{eq:firstcross}.
Call them early and late according to their final times. The
signed difference, late minus early, starts at zero and ends at
least $(T+2)h+M$. Take the boundary immediately after the last
one at which it was at most $(T+1)h$. At the new boundary it
is at most $(T+1)h+M$. The late path must therefore still advance
by at least $h$. Write $a'$ for its time at this new boundary.

Use the late vertex as a root for the child stage. Its first
crossing of $a'+h$ comes no later than the end of the pair.
At every counted level of the child, the late guide has time
less than $a'+h$ and the early guide has time less than $a'-Th$.
All child vertices have times in $[a',a'+h)$. The induction
hypothesis gives $i$ of them on a common level. Place the early
guide first on that level. Its gap to the first child exceeds
$Th$, while one plus the sum of all internal gaps is at most $h$.
This proves \eqref{eq:gaps}.

For the partition, take the last common vertex of the two guide
paths up to the new boundary. Make their prefixes to it identical.
After it the guides are distinct up to that boundary, and from
there the early guide is separated from every counted child.
All child paths use the same access to the child root. This gives
exactly the required sequence of splits. All the levels used are
counted in the parent.
\end{proof}

\subsection{Forcing a possible meeting}\label{sec:meet}

The paths from \lema{lem:gaps} might seem free to finish at
unrelated stack positions. We now make the choice of their root
part of the argument. Write $h=h_m$, $k=m+1$ and put
\[
 b=\left\lceil\log_2((p+2)(h+2))\right\rceil,\qquad
 r=8(p+1)^2 b,\qquad U=rh .
\]

\begin{lemma}[One common live target]\label{lem:meet}
Starting at a vertex of time $a$ with $a+U\le H$, there is a
descendant root for \lema{lem:gaps} at stage $m$ such that all
$k$ selected vertices can reach a common live vertex of time
strictly below $a+U$.
\end{lemma}
\begin{proof}
Fix $c=a+U$ throughout. Mark each live vertex reachable from the
start whose time is below $c$ and which has an edge to time at
least $c$. These are the \emph{sources} of crossing edges.
There are at most $pN_U\le p(U+2)^p$ marks by Corollary~\ref{lem:count}.
For each reachable $v$ of time below $c$, let $E(v)$ be the set
of marks reachable from $v$, allowing $v$ itself. Every such set
is nonempty, and moving to a descendant can only decrease it.

Apply \lema{lem:gaps} to the current root $v$, initially the
start. Call the selected vertices $v_0,\ldots,v_m$. If their
sets have a common mark, we are done. Otherwise each mark of
$E(v)$ is absent from at least one set. Hence
\[
             \sum_{j=0}^m |E(v_j)|\le(k-1)|E(v)|.
\]
Restart at a vertex with at most $(1-1/k)|E(v)|$ marks.
This advances time by less than $h$. Thus all $r$ applications
are available if needed. But after $r$ failed applications the
nonempty set would have size at most
\[
   p(U+2)^p (1-1/k)^r \le p(U+2)^p e^{-r/k}<1 .
\]
Indeed $\log_2(U+2)\le 4+2\log_2(p+1)+\log_2 b+\log_2 h
\le 5b$ and $r/k\ge8(p+1)b$. This proves the lemma.
\end{proof}

\begin{theorem}[Simultaneous compensation]\label{th:diamond}
If the graph hypotheses hold with the list \eqref{eq:stages}
and $H\ge pU$, then $\mathcal D_m(T)$ holds. In fact the paths
can be taken on a reachable stack factor, and all are shortest
between their common endpoints on that factor.
\end{theorem}
\begin{proof}
Apply \lema{lem:meet} starting at the source, then again starting
at the common mark just obtained, for $p$ applications. Each
advances time by less than $U$. In each application use an access
to the selected root, the paths of \lema{lem:gaps}, and paths
from the selected vertices to their common mark. After the cut,
choose one outgoing edge towards the mark at each vertex used.
The paths then stay together once they have met. Equal total
costs follow by telescoping the vertex times. Global optimality
on this factor follows by replacing any cheaper subpath in a
minimum arrival.

Concatenate one path per application. At most $p-1$ applications
can change strongly connected component, since the condensation
graph is acyclic. In an application with both endpoints in the
same component all intermediate states of \emph{every} alternative
also lie in that component. Use its selected root and mark.
The cut is interior, since the times there are distinct. No edge
used in this argument enters a finished vertex.
\end{proof}

The intersection argument concerns sets of \emph{vertices}, not
sets of states at different levels. A common state at two different
positions would give no equality between the total costs. Also,
we have never asserted a local identity after restricting the
polynomial to paths going through a chosen mark.

\subsection{Adding the alternative-endpoint requirement}
Use the stronger condition of \sref{sec:refinements}.
\begin{corollary}[A meeting with alternatives]\label{cor:both}
Use the scalar identity in addition to the list for
\te{th:diamond}. At horizon $H=p(pU+M+1)$ the graph forces
$\widehat{\mathcal D}_m(T)$.
\end{corollary}
\begin{proof}
Apply \lema{lem:clean} with $L=pU$. From the resulting root of
time $a$ repeat the $p$ applications of \lema{lem:meet}. All
selected paths have times below $a+pU$ and are strictly before
the common level $d$. Trim the common tail from the first full
meeting onwards. This preserves all cost equalities. For every
vertex with more than $B_1$ remaining cost to that meeting,
apply \lema{lem:avoid} at the meeting level. The alternative live
vertex has a different state. This gives exactly the claimed
additional condition.
\end{proof}

In particular if $T>B_1$, every track except possibly the last
at the cut needs an alternative, since $b_i-b_m=a_m-a_i\ge T$
for $i<m$. There is no claim that the alternatives themselves
satisfy a local identity.

\subsection{A finite threshold for the return-table test}\label{sec:test}
A priori one might try a succession of larger and larger values
of $T$. We prove that a single value suffices for the finite
return-table pattern. The proof also explains what the compensation
condition measures.

For each component use two copies of the graph of $k$-tuples of
states. A step uses one stack letter $X$ on every coordinate.
Keep only the partition changes allowed on the corresponding
side of the cut. In the first copy a partition has singleton
initial members and one remaining group. An edge either retains
it or peels off its next member. In the second copy the partition
may only coarsen. From a tuple of distinct states insert a bridge
to the same tuple in the second copy. Try all diagonal starts in
the first copy and diagonal ends in the second. For $m=p$ the
bridge is impossible, so assume $m<p$ in the size estimates.

For an edge $e$ with coordinate costs $c_0,\ldots,c_m$, let
\[
 A_{je}=c_j-c_{j-1},\qquad
 G_{je}=\begin{cases} A_{je}&\text{in the first copy},\\
                         0&\text{in the second copy} .
          \end{cases}
\]
Both vectors are zero on bridges. Let $B$ be the incidence matrix
(outgoing minus incoming), and $b$ the unit supply at the start
and unit demand at the end. Edge multiplicities $x$ of a walk
satisfy
\begin{equation}\label{eq:flow}
                 Bx=b,\qquad Ax=0,\qquad g=Gx
\end{equation}
when the costs agree. Conversely nonnegative integer counts with
the balance $Bx=b$ are realised by a walk if their positive
support is connected after forgetting directions and isolated
vertices. Add an edge from end to start, take a directed Euler
tour and cut at that edge.

For the stronger test, make all diagonal tuples in the second
copy terminal. Fix the final state $q_f$ and add a finite
check read backwards. Initially $V=Q\setminus\{q_f\}$ and all
$k$ counters are zero. On reversing a stack step $X$, replace
$V$ by $\{q:\exists r\in V,\ qR_Xr\}$ and add each coordinate's
cost to its counter, capping at $B_1+1$. Reject whenever a capped
counter at $B_1+1$ has its corresponding current state outside
$V$. The bridge changes nothing. This computes exactly the states
from which an alternative endpoint is possible. Use the reversed
edges of this check in the forward product graph, with the
prescribed end data and arbitrary valid start data. Enumerate
start and end vertices of the product. The equations
\eqref{eq:flow} still refer to the original edge costs.

Take $N=10(p+|\Gamma|+2)^{2p+4}$ for the original graph. For the
stronger test multiply it by $(2^p(B_1+2)^p)^2$, covering both
endpoint annotations of an edge. In either case $N$ bounds the
number of vertices plus edges. The following proof applies to
either pattern, with its corresponding graph. Put
\begin{equation}\label{eq:T}
               D_0=(NM)^{2p},\qquad T_*=3NMD_0+B_1+1.
\end{equation}
Every square minor of the matrix formed by stacking $B,A,G$ has
absolute value at most $D_0$. Expand along at most $2p$ cost rows,
each costing at most $NM$. A square minor of an incidence matrix
has absolute value at most one, by expansion on a column with at
most one nonzero entry, or by row dependence if there is no such
column.

\begin{theorem}[One threshold and independent directions]\label{th:cone}
The following are equivalent. The same equivalence holds with
$\widehat{\mathcal D}$ and the augmented graph throughout.
\begin{enumerate}
\item $\mathcal D_m(T_*)$ holds.
\item On the positive support of one equal-cost start-to-end walk
there are nonnegative integral circulations $y_1,\ldots,y_m$,
supported on that same set of edges, with
\begin{equation}\label{eq:dirs}
 By_j=0,\quad Ay_j=0,\quad
 G_l y_j=0\quad(l>j),\qquad G_j y_j>0 .
\end{equation}
Here $G_l$ denotes row $l$ of $G$. A circulation may use only
part of the support.
\item $\mathcal D_m(T)$ holds for every positive integer $T$.
\end{enumerate}
\end{theorem}
\begin{proof}
Take counts $x$ for the first assertion. Work on its support.
For fixed $j$, retain the equations $Bz=b$, $Az=0$ and
$G_lz=g_l$ for $l>j$, with rational $z\ge0$. Start at $x$.
If there is no direction as in \eqref{eq:dirs}, we can reduce
the positive support to independent columns without decreasing
$G_jz$. Indeed for dependent columns take a nonzero rational
kernel vector on that support, choosing a sign with nonnegative
objective change. If the change is zero, arrange a negative
coordinate. If it is positive and the vector is nonnegative,
clearing denominators gives the excluded direction. Otherwise
move until a positive coordinate first becomes zero.

At independence choose a nonsingular square subsystem.
Cramer's rule, expanding its replaced column, bounds every
remaining entry by $D_0(2+\sum_{l>j}g_l)$, since the denominator
has absolute value at least one. Hence
\[
  g_j\le G_jz\le NMD_0\left(2+\sum_{l>j}g_l\right),
\]
contradicting \eqref{eq:gaps} at $T_*$. This works on the original
support for every $j$.

Conversely, start with the walk of the second assertion. Add
sufficiently large integer multiples of $y_j$ in order
$j=m,m-1,\ldots,1$. Each addition can enforce the current
inequality without changing any later gap. Total cost agreement
and the positive support are preserved. The Euler argument
gives a walk for the prescribed $T$. The remaining implication
is immediate.
\end{proof}

The $m$ columns $Gy_j$ are triangular with nonzero diagonal, so
they are independent. In particular the suffix must be able to
offset $m$ independent variations of the prefix on a single
support. A direction can combine several closed walks. Pumping
one chosen cycle per gap would require an additional argument.

\subsection{A singly exponential decision procedure}

\begin{proposition}\label{pr:small}
The test for $\mathcal D_m(T_*)$ takes deterministic time
$2^{\mathrm{poly}(s)}$.
\end{proposition}
\begin{proof}
We first bound the length of a shortest witness. Fix, for the
proof only, the positive support of an existing witness.
On it write $x=\mathbf1+u$. Add $m$ nonnegative integer slack
variables to turn \eqref{eq:gaps} into equations, and keep $Bx=b$
and $Ax=0$. Move the constant right-hand side to a last column
with variable $t$, initially equal to one. This is a homogeneous
integer system in at most $n=N+p+1$ nonnegative variables.

Every minor of this system has absolute value at most
\[
             D_1=\big(10N^2(p+1)(M+1)(T_*+1)\big)^{2p+4}.
\]
Indeed expand first on the last column if present. Its entries
are at most $2N(p+1)(M+1)(T_*+1)$ in absolute value, including
the shift by $\mathbf1$. Then expand on at most $2p$ nonincidence
rows with entries bounded by $(p+1)(M+1)(T_*+1)$.
The remaining incidence matrix has possible extra zero columns.

Any nonnegative solution is a sum of at most $n$ nonnegative
real multiples of integral kernel vectors with entries at most
$D_1$. To see this, choose a nonzero nonnegative kernel vector
of minimal support inside the current support. Its restricted
kernel is one-dimensional, since otherwise a perturbation
independent of that vector could eliminate a positive coordinate.
Cofactors give an integral generator with the asserted bound
(including the case of a zero column). Subtract the largest
permitted multiple and repeat on the smaller support.

Apply this to the given integral solution with $t=1$. The
coefficient of each generator with positive last coordinate is
at most one. For each of the others subtract the integer part of
its coefficient times that generator. The remainder is integral,
nonnegative, has $t=1$, and has all coordinates at most $nD_1$.
Restoring the ones in $x$ preserves the connected support.
There is therefore a witness of length at most $L_*=N(1+nD_1)$.

No support enumeration is needed. Search the tuple graph up to
that length, storing the vertex, length and the $2m$ cumulative
entries for $A$ and $G$. Each entry lies in $[-ML_*,ML_*]$.
Test zero total differences and \eqref{eq:gaps} at the end.
The logarithms of $N,M,T_*,D_1,L_*$ are polynomial in $s$,
as is $m$, giving the stated deterministic bound.
\end{proof}

\subsection{Proof of the refined bound}

\begin{proof}[Proof of \te{th:refine}]
By \te{th:cone} the quantifier over positive $T$ in the definition
of $\mu$ can be replaced by the one threshold $T_*$ of
\eqref{eq:T}. The same holds for $\widehat\mu$ with the larger
graph. Use Proposition~\ref{pr:small} for $m=1,\ldots,p-1$.
If none fails, the parameter is $p$. This proves the claimed
computability.

When $m=p$ the required $p+1$ distinct states are impossible
for every $T$, so we may use $T=1$ without constructing a tuple
graph. For $m=\mu<p$ use $T=T_*$. In either case take $H=pU$
in \te{th:diamond}.
Its conclusion is excluded, so the search in \sref{sec:algorithm} applies
with $L=H$. We repeat the estimate of \sref{sec:recurrence}
with $m$ stages.
Since $\log T_*$ is polynomial in $s$, the replacement of
$h_{i-1}$ by $K_i$ in \eqref{eq:stages} increases
$1+\log\log(h_{i-1}+4)$ by at most a polynomial in $s$.
Equation~\eqref{eq:firstcross} gives
\[
 \log S=O((p+1)\log(K_i+M+p+4)+(M+1)\log(\sigma+1)).
\]
Consequently $Q_i=1+\log\log(h_i+4)+P(s)$ satisfies
$Q_i\le P(s)Q_{i-1}^2$ for a sufficiently large polynomial
$P$. Hence $\log Q_m=O(2^m\log(s+2))$. Multiplication by $pr$
in the meeting argument does not change the stated horizon
bound after increasing $C$. The finite test itself takes singly
exponential time. For the stronger version use Corollary~\ref{cor:both}
and its larger horizon. The extra factor and the added scalar
order do not change the estimate.
\end{proof}

\clearpage
\phantomsection
\end{document}